\documentclass[10pt,twocolumn,letterpaper]{article}
\usepackage[top=0.95in,bottom=1.0in,left=0.82in,right=0.82in,columnsep=0.3in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{textcomp}
\usepackage{microtype}
\usepackage{booktabs,array,tabularx}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{titlesec}
\usepackage{caption}
\usepackage[hyphens]{url}
\definecolor{linkc}{rgb}{0.0,0.36,0.52}
\usepackage[colorlinks=true,linkcolor=linkc,citecolor=linkc,urlcolor=linkc,
  pdftitle={A Clearing Price Without a Book: Leak-free batch auctions across single and coupled markets, inside-MPC fill clamping, and shielded settlement},
  pdfauthor={Ember Arlynx},
  pdfsubject={Release 1 (2026-12-23), revised 2026-12-26}]{hyperref}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,decorations.pathreplacing}
\tikzset{
  >={Stealth[length=1.7mm,width=1.3mm]},
  every picture/.style={line width=0.5pt,font=\footnotesize},
  lbl/.style={font=\scriptsize,inner sep=1pt},
  bx/.style={draw,align=center,inner sep=2.5pt,font=\scriptsize},
  grey/.style={fill=black!18},
  faint/.style={draw=black!45,text=black!55},
}

\titleformat{\section}{\Large\bfseries}{\thesection}{0.8em}{}
\titleformat{\subsection}{\large\bfseries}{\thesubsection}{0.7em}{}
\titlespacing*{\section}{0pt}{2.2ex plus .6ex minus .2ex}{1.1ex}
\titlespacing*{\subsection}{0pt}{1.7ex plus .5ex minus .2ex}{0.8ex}
\setlist{nosep,leftmargin=1.6em}
\newtheoremstyle{result}{0.9ex}{0.6ex}{}{}{\bfseries}{.}{0.5em}{}
\theoremstyle{result}
\newtheorem{res}{Result}
\newtheoremstyle{plainish}{0.7ex}{0.6ex}{\itshape}{}{\bfseries}{.}{0.5em}{}
\theoremstyle{plainish}
\newtheorem{thm}{Theorem}

\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\newcommand{\F}{\mathbb{F}}
\newcommand{\K}{\mathbb{K}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\ps}{p^{\star}}
\newcommand{\ys}{y^{\star}}
\newcommand{\Dg}{D_{>}}
\newcommand{\Dge}{D_{\ge}}
\newcommand{\Bg}{B_{>}}
\newcommand{\Bge}{B_{\ge}}
\newcommand{\Beq}{B_{=}}
\newcommand{\Ale}{A_{\le}}
\newcommand{\Aeq}{A_{=}}
\newcommand{\lft}{S_{\star}}
\newcommand{\turn}{\mathit{rem}}
\newcommand{\sh}[1]{[#1]}
\newcommand{\ind}[1]{\mathbf{1}[#1]}
\newcommand{\eps}{\varepsilon}
\newcommand{\Adv}{\mathrm{Adv}}
\newcommand{\kB}{\,kB}
\newcommand{\MB}{\,MB}
\newcommand{\isa}[1]{{\small\ttfamily\begingroup\def\_{\char`\_\allowbreak}#1\endgroup}}
\newcommand{\lean}[1]{{\small\ttfamily\begingroup\def\_{\char`\_\allowbreak}#1\endgroup}}
\newcommand{\para}[1]{\smallskip\noindent\textbf{#1}\quad}
\newcommand{\RR}{\raggedright\arraybackslash}
\newcommand{\rpart}[1]{\par\smallskip\noindent\emph{#1}\ }

\begin{document}

\twocolumn[{%
\begin{center}
{\LARGE\bfseries A Clearing Price Without a Book\par}
\vspace{0.6ex}
{\large Leak-free batch auctions across single and coupled markets, inside-MPC fill clamping, and shielded settlement\par}
\vspace{1.6ex}
{\large Ember Arlynx\par}
\vspace{0.3ex}
{\small \texttt{ember@ember.software} \quad$\cdot$\quad ORCID 0009-0002-3750-9516\par}
\vspace{0.2ex}
{\small 23 December 2026, revised 26 December 2026 \quad$\cdot$\quad \emph{IACR AI Policy: Predominantly AI-generated work}\par}
\vspace{0.2ex}
{\small \href{https://doi.org/10.5281/zenodo.25568620}{\texttt{doi:10.5281/zenodo.25568620}} \quad$\cdot$\quad \href{https://doi.org/10.5281/zenodo.25568619}{\texttt{doi:10.5281/zenodo.25568619}} (all versions)\par}
\end{center}
\vspace{0.6ex}
{\small\noindent\textbf{Abstract.}\quad
A uniform-price batch auction that computes its clearing price from published aggregate demand and supply reveals its
order book, because finite differences of those curves equal the quantities resting at each price level. We present a
clearing protocol for a committee of $n = 3f+1$ validators holding degree-$f$ Shamir shares of pre-masked sealed orders
whose only public market outputs are the least equilibrium price and the order count. At the clearing price active buyers
execute ahead of seller buy-backs, which maximizes traded volume, and an $O(\sqrt{B})$-comparison block search over the
residuals of the $B$ orders clamps every fill under the shares, so that a trader learns its fill and no residual. For
this protocol, with ideal preprocessing and private channels, exact simulation against $f$ malicious validators and any
malicious traders, and correctness of the price and of every clamped fill, are machine-checked in Isabelle/CryptHOL, as
are price optimality and volume maximality. An optional certificate over $\F_{8191^{13}}$ detects a violated equilibrium
condition of unit orders with soundness error $2^{-169}$ for uniformly random weights; for the implemented weights,
expanded from $22$ opened coins, the error is $2^{-169} + \Adv^{\mathrm{prg}}_G$, or $2^{-169} + q\,2^{-286}$ after $q$
classical random-oracle queries, also machine-checked ($2^{-169} + q_{\mathrm{q}}\,2^{-142}$ on paper against $q_{\mathrm{q}}$ quantum queries). We extend the protocol to $K$ books coupled by minting complete sets, and for
settlement give a shielded JoinSplit ledger and a Legendre--Fenchel duality certificate that is verified in $O(M + K)$
operations for $M$ orders with a bounded number of price tiers each, so that neither solver nor committee is trusted for
optimality. Total unimodularity of the interval-basket order language, soundness and welfare optimality of the duality
certificate, and vault conservation of the ledger are machine-checked in Lean~4; coupled-market privacy, preprocessing,
adaptive corruption, quantum random-oracle bounds, and settlement privacy are proved on paper. At $n = 100$, $1{,}000$ unit
orders, and $256$ levels, each validator sends $640.6$\kB{} ($662.3$\kB{} certified) for one good and $7.2$--$9.6$\MB{} for $8$ coupled
goods; an order occupies $1.2$\kB{} on chain, comprising a $94$\,B masked order inside its $780$\,B signed cell, a
$142$\,B reservation, and a $279$\,B receipt share.\par}
\vspace{2.5ex}
}]

\section{Introduction}\label{sec:problem}

Two batch auctions close at noon on an eight-level tick grid $0,\dots,7$. In the first, Alice bids $4$ for one unit and
Bob asks $5$ for the unit he owns; they do not trade, and the clearing price is $4$. In the second, Alice bids $4$ and
Bob asks $4$; the clearing price is again $4$, and one unit trades from Bob to Alice regardless of which of them
reserved the earlier order slot. An observer who sees only the clearing price cannot tell whether a trade took place.
We require that an observer who also sees every public message of the clearing protocol, and who controls up to $f$ of
the $n = 3f+1$ validators together with arbitrary traders, learns nothing beyond that price, the order count, which
reserved slots went unused, and its own traders' fills.

Computing a uniform clearing price in the standard way violates this requirement. In the frequent-batch-auction design
of Budish, Cramton and Shim~\cite{budish2013hft}, the exchange announces the aggregate supply and demand schedules at
the end of each batch interval. The decrement of aggregate demand across level $p$ is the exact quantity resting at
$p$, so the curves disclose the entire order book stripped of trader identities; in $K$ goods, $(K+1)$-st mixed finite
differences of aggregate indirect utility similarly recover every individual bid on the grid. Aggregate quantities must
therefore remain secret-shared throughout price discovery and rationing.

We delegate clearing to an existing Byzantine fault-tolerant validator set of size $n = 3f+1$ tolerating up to $f$
malicious validators and any coalition of traders. Traders reserve slots, obtain shares of a preprocessed random order
over per-slot post-quantum channels, publish one masked difference on chain, and go offline; validators open no share
of the clearing until consensus has fixed the batch's admitted strings, following the release-on-commit discipline
established in a companion paper~\cite{arlynx2026whenmay}. The protocol must satisfy three properties:
\begin{itemize}
\item \emph{Privacy.} Every opened value is either uniformly masked by a fresh secret or a deterministic function of
  the public output and corrupt traders' own fills, yielding zero statistical leakage under ideal preprocessing.
\item \emph{Output delivery.} Every trader recovers its exact clamped fill $x_o \in [0, q_o]$ at any later time from
  one public opening and one stored field element.
\item \emph{Robustness.} Arbitrary wrong, missing or delayed shares from up to $f$ validators neither alter any
  decoded price or fill nor stall termination once $2f+1$ honest validators hold preprocessed shares.
\end{itemize}

Section~\ref{sec:price} derives the single-good price and proves that side-aware priority at $\ps$ maximizes crossing
volume while characterizing what an exact price inherently reveals. Section~\ref{sec:clearing} presents pre-masked
order submission, multi-way digit search, the inside-MPC $O(\sqrt{B})$ telescoped block-search clamp that closes
multi-unit sandwich leakage, and the $\F_{8191^{13}}$ equilibrium certificate. Section~\ref{sec:multigood} characterizes
the unimodular multi-good demand boundary and extends leak-free clearing to complete-set conversion markets and
capacity-limited transmission trees. Section~\ref{sec:settlement} gives the shielded note-pool settlement ledger and
the Legendre--Fenchel duality certificate that removes committee trust for price correctness; the ledger and the
certificate verifier are implemented, and conservation of the ledger, soundness of the certificate, and unimodularity of
the order language are machine-checked in Lean~4. Sections~\ref{sec:proved} to~\ref{sec:limits} state all formal
results, measured costs, related work, and limitations.

\section{Single-good format, maximal-volume crossing, and price leakage}\label{sec:price}

\para{Why buy-back pricing needs side-aware priority.} Klemperer's product-mix representation~\cite{klemperer2018product,baldwin2023solving}
treats a seller of $q_o$ units at reserve $L_o$ as contributing $q_o$ units to aggregate supply while bidding to buy
those $q_o$ units back at every price strictly below $L_o$. That reduction collapses two-sided supply and demand into a
single non-increasing excess-demand staircase $E(p) = \Dg(p) - S$ whose first non-positive step is the least Walrasian
clearing price $\ps$. At $\ps$ itself, however, a seller's buy-back is economically the opposite of a buyer's bid: if
tie-breaking at $\ps$ ignores order side $\varsigma_o$, a seller occupying Slot~0 ahead of a buyer in Slot~1 at the same
limit $\ps$ buys back its own unit first and suppresses a mutually profitable trade. Ordering marginal priority
\emph{side-aware}---active buyers in forward slot order before seller buy-backs in reverse slot order---leaves the
excess-demand staircase $E(p)$ and price $\ps$ untouched while guaranteeing that all crossing volume trades and only
the longer side is rationed.

\para{Orders and least equilibrium price.} Prices lie on the integer grid $0,\dots,N-1$ with $N = 2^k$. An order $o$ in
slot $o \in \{0,\dots,B-1\}$ is a triple $(L_o, q_o, \varsigma_o)$ of limit price $L_o < N$, integer quantity
$0 \le q_o \le Q$ ($Q = 1$ for unit orders, $Q = 2^b - 1$ for $b$-bit multi-unit blocks), and side
$\varsigma_o \in \{0,1\}$. A buyer ($\varsigma_o = 0$) demands $q_o$ units below $\ps$, up to $q_o$ at $\ps$, and $0$
above $\ps$. A seller ($\varsigma_o = 1$) brings $q_o$ units of supply and demands to retain $q_o$ units when
$\ps < L_o$, up to $q_o$ when $\ps = L_o$, and $0$ when $\ps > L_o$ (selling $q_o - x_o$ units when its post-clearing
holding is $x_o$). Write $\Dg(p) = \sum_o q_o\ind{L_o > p}$ for strict total demand, $S = \sum_o q_o\varsigma_o$ for
total supply, and $E(p) = \Dg(p) - S$ for excess demand. The clearing price is
\begin{equation}\label{eq:price}
  \ps = \min\{\,p \ge 0 : E(p) \le 0\,\}.
\end{equation}
Figure~\ref{fig:books} illustrates the two auctions of Section~\ref{sec:problem}: in both, $S = 1$ and $E(p)$ drops
from $+1$ at $p = 3$ to $\le 0$ at $p = 4$, giving $\ps = 4$.

\begin{figure}[t]
\centering
% The two auctions of the introduction. Bids: Alice 4. Bob's ask: 5 on the left, 4 on the right. One unit each.
\begin{tikzpicture}[x=1cm,y=1cm]
\def\axes{%
  \draw[->] (0,0) -- (3.55,0); \node[lbl,anchor=north] at (3.5,-0.06) {$p$};
  \draw[->] (0,0) -- (0,1.95);
  \foreach \p in {0,...,7} {\draw (0.45*\p,0) -- (0.45*\p,-0.06); \node[lbl,anchor=north] at (0.45*\p,-0.06) {\p};}
  \foreach \u in {1,2} {\draw (0,0.75*\u) -- (-0.06,0.75*\u); \node[lbl,anchor=east] at (-0.08,0.75*\u) {\u};}
  \draw[densely dashed] (0,0.75) -- (3.4,0.75);
  \draw[densely dotted,line width=0.8pt] (1.8,0) -- (1.8,1.75);
  \node[lbl,anchor=south] at (1.8,1.75) {$\ps=4$};}
\tikzset{cl/.style={circle,fill,inner sep=1.15pt},op/.style={circle,draw,fill=white,inner sep=1.05pt}}
\begin{scope}
  \axes
  \draw[line width=1.1pt] (0,1.5) -- (1.8,1.5) (1.8,0.75) -- (2.25,0.75) (2.25,0) -- (3.4,0);
  \node[op] at (1.8,1.5) {}; \node[cl] at (1.8,0.75) {}; \node[op] at (2.25,0.75) {}; \node[cl] at (2.25,0) {};
  \node[lbl,anchor=south] at (0.7,1.53) {$\Dg(p)$};
  \node[lbl,anchor=south] at (0.55,0.77) {$S$};
  \node[lbl,align=center] at (1.7,-0.75) {Alice bids 4, Bob asks 5\\\textbf{no trade}};
\end{scope}
\begin{scope}[xshift=4.4cm]
  \axes
  \draw[line width=1.1pt] (0,1.5) -- (1.8,1.5) (1.8,0) -- (3.4,0);
  \node[op] at (1.8,1.5) {}; \node[cl] at (1.8,0) {};
  \node[lbl,anchor=south] at (0.7,1.53) {$\Dg(p)$};
  \node[lbl,anchor=south] at (0.55,0.77) {$S$};
  \node[lbl,align=center] at (1.7,-0.75) {Alice bids 4, Bob asks 4\\\textbf{one unit, Bob to Alice}};
\end{scope}
\node[draw,line width=0.9pt,inner sep=4pt,font=\scriptsize] (pub) at (3.9,-1.95) {Public, for both: price 4, two orders, no unused slot};
\draw[->] (1.7,-1.1) -- (1.7,-1.68);
\draw[->] (6.1,-1.1) -- (6.1,-1.68);
\end{tikzpicture}
\caption{The two running-example auctions. The solid staircase is strict demand $\Dg(p)$, including Bob's buy-back bid
below his ask; the dashed line is total supply $S = 1$. Filled dots mark step values. In both auctions $\ps = 4$ is the
first level where $\Dg(p) \le S$.}\label{fig:books}
\end{figure}

\para{Side-aware crossing priority.} Let $\Bge(p) = \sum_{o:\varsigma_o=0} q_o\ind{L_o \ge p}$ be active buy demand at
or above $p$ (decomposed into strict $\Bg(p)$ and marginal $\Beq(p)$) and let
$\Ale(p) = \sum_{o:\varsigma_o=1} q_o\ind{L_o \le p}$ be active sell supply at or below $p$. Because sellers with
$L_o > p$ appear in both $\Dg(p)$ and $S$, the residual supply available to orders at $\ps$ satisfies
$\lft = S - \Dg(\ps) = \Ale(\ps) - \Bg(\ps) \ge 0$. Define each order's side-aware residual turn at $\ps$ by serving
buyers in forward slot order $0,\dots,B-1$ and seller buy-backs in reverse slot order $B-1,\dots,0$:
\begin{equation}\label{eq:side-turns}
\begin{aligned}
  \turn_o^{\mathrm{buy}} &= \lft - \!\!\sum_{o' < o:\, L_{o'}=\ps,\, \varsigma_{o'}=0}\!\! q_{o'}, \\
  \turn_o^{\mathrm{sell}} &= \lft - \Beq(\ps) - \!\!\sum_{o' > o:\, L_{o'}=\ps,\, \varsigma_{o'}=1}\!\! q_{o'}.
\end{aligned}
\end{equation}
Order $o$'s post-clearing holding $x_o$ is $q_o$ if $L_o > \ps$, $0$ if $L_o < \ps$,
$\min(\max(\turn_o^{\mathrm{buy}},0), q_o)$ if $L_o = \ps$ and $\varsigma_o = 0$, and
$\min(\max(\turn_o^{\mathrm{sell}},0), q_o)$ if $L_o = \ps$ and $\varsigma_o = 1$. A buyer trades $x_o$ units; a seller
trades $q_o - x_o$ units.

Consider Auction~II when Bob (ask $4$, $\varsigma_0 = 1$) holds Slot~0 and Alice (bid $4$, $\varsigma_1 = 0$) holds
Slot~1. Here $\lft = 1$ and $\Beq(4) = 1$. Alice receives $\turn_1^{\mathrm{buy}} = 1$, so $x_1 = 1$ (she buys one
unit); Bob receives $\turn_0^{\mathrm{sell}} = 1 - 1 = 0$, so $x_0 = 0$ (he retains zero units and sells one). Reversing
their slots gives the same trade. Under the total-volume identity
\[
\begin{aligned}
  &\Bg(\ps) + \min\bigl(\Ale(\ps)-\Bg(\ps),\,\Beq(\ps)\bigr) \\
  &\quad = \min\bigl(\Bge(\ps),\,\Ale(\ps)\bigr),
\end{aligned}
\]
every crossing unit trades, the shorter side at $\ps$ fills $100\%$, and forward slot priority rations only the longer
side---earlier-slot buyers acquire units first when $\Bge(\ps) > \Ale(\ps)$, and earlier-slot sellers have
$\turn_o^{\mathrm{sell}} \le 0$ (zero unsold buy-back) first when $\Ale(\ps) > \Bge(\ps)$ (Result~\ref{res:price}).

\para{What an exact price reveals.} Because our protocol leaks nothing beyond $(B, R, \ps)$ publicly and $x_o$ to
trader $o$, any remaining inference comes from the mathematical outputs themselves (Result~\ref{res:price}):
\begin{itemize}
\item \emph{Trade existence is hidden.} Auctions~I and~II share $(B, \ps) = (2, 4)$, yet Auction~I trades $0$ units and
  Auction~II trades $1$.
\item \emph{Resting limit at positive prices.} Whenever $\ps > 0$, some order with $q_o > 0$ has $L_o = \ps$; otherwise
  $\Dg(\ps - 1) = \Dg(\ps) \le S$, contradicting the minimality of $\ps$.
\item \emph{Non-crossing books.} When a buyer is present and no bid strictly exceeds any ask, $\ps$ equals the highest
  buyer limit: below that limit every seller and at least one buyer demand units, so $\Dg(p) > S$. In a thin two-party
  batch, submitting an extreme ask therefore probes the lone buyer's bid unless market rules enforce a minimum depth.
\item \emph{Rationing boundary bit.} Because trader $o$ receives only its clamped holding $x_o \in [0, q_o]$, a fully
  filled or zero-filled marginal trader learns only the sign of its residual turn, never the raw un-clamped surplus or
  deficit. Under any deterministic slot-order rationing rule, a trailing 1-unit order at $\ps$ still learns one bit:
  whether residual supply ran out ahead of its slot.
\end{itemize}

\section{Leak-free search, inside-MPC clamping, and certification}\label{sec:clearing}

\subsection{Shamir openings and pre-masked order slots}\label{sec:open}

\para{Why degree $f$ and pre-masked order slots are forced.} Among $n = 3f+1$ validators, any $2f+1$ agreeing shares
contain at least $f+1$ honest points and therefore determine a unique degree-$f$ polynomial regardless of up to $f$
wrong, missing or arbitrarily delayed shares; raising the sharing degree above $f$ forfeits unique error correction.
Conversely, an adversary holding $f$ corrupt shares of $\sh{x}$ learns nothing before opening, and once $x$ is opened
those $f$ shares plus $F(0) = x$ fix the entire degree-$f$ polynomial by Lagrange interpolation, so honest validators'
broadcast shares carry zero information beyond $x$ itself. Applying this principle to order entry, if traders shared
their own orders they would need zero-knowledge validity proofs and synchronous degree checks against split-polynomial
equivocation; instead, preprocessing a complete random well-formed order per slot reduces submission to publishing a
group difference, making malformed orders syntactically impossible.

Write $\sh{x}$ for a degree-$f$ Shamir sharing~\cite{shamir1979share} over a Mersenne prime field $\F_P$
($P = 2^{13}-1 = 8191$ for unit orders, $P = 2^{19}-1 = 524287$ for multi-unit blocks up to $Q = 255$), evaluated at
validator abscissae $\alpha_j = j$. Every protocol opening obeys one invariant:
\begin{quote}
\emph{An opened sharing is either masked by a fresh uniform secret used in no other opening, or equals a deterministic
function of the ideal outputs and earlier openings.}
\end{quote}

During offline preprocessing, the committee generates for each slot $o$ a uniform secret order unknown to all parties:
for each price digit $j \in \{1,\dots,\ell\}$ of width $w_j$ bits ($\sum_j w_j = k$), a one-hot indicator table
$\sh{\ind{\lambda_{o,j} = h}}$ for $h < 2^{w_j}$; a side bit $\sh{\beta_o}$; $b$ quantity bits $\sh{r_{o,i}}$ when
$b > 0$; digit-scaling pairs $(\sh{a_{o,j}}, \sh{a_{o,j}\ind{\lambda_{o,j}=h}})$ (and $\sh{a_{o,1}\beta_o}$ for
blocks); and an output pad $\sh{\rho_o}$. Using a committed per-ticket ML-KEM-768~\cite{nist2024fips203} schedule
that never releases decapsulation keys publicly (\texttt{Kind::Sealed}~\cite{arlynx2026silent}), the trader commits the
Merkle root of $n$ ciphertexts on chain; each validator replies privately under one ML-DSA-65~\cite{nist2024fips204}
signed round root with its packed shares of $(\lambda_o, \beta_o, r_o)$ and $\rho_o$. Decoding $2f+1$ agreeing replies,
the trader posts its \emph{masked order}
\[
\begin{aligned}
  \Delta_o = \bigl(&(L_{o,j} - \lambda_{o,j} \bmod 2^{w_j})_{j=1}^\ell,\ \varsigma_o \oplus \beta_o,\\
                   &(q_{o,i} \oplus r_{o,i})_{i=0}^{b-1}\bigr),
\end{aligned}
\]
signed under the slot's one-time admission key ($94$\,B on chain with header for unit orders, $95$\,B for blocks).
Validators cyclically rotate each digit table by $\Delta_{o,j}$ and XOR-flip the side and quantity bits by local
affine operations (Figure~\ref{fig:ticket}), then erase all slot decapsulation keys once consensus fixes the batch
(Figure~\ref{fig:flow}). Any slot without a valid-length bitstring is marked unused ($o \in R$).

\begin{figure}[t]
\centering
% Alice's slot at eight levels: random order (1, sell), her order (4, buy), masked order (3, flip).
\begin{tikzpicture}[x=1cm,y=1cm]
\def\w{0.62}
\newcommand\vect[3]{% y, position of the one, side bit
  \foreach \i in {0,...,7} {
    \ifnum\i=#2 \fill[black!18] (\w*\i,#1) rectangle (\w*\i+\w,#1-0.46);\fi
    \draw (\w*\i,#1) rectangle (\w*\i+\w,#1-0.46);
    \node[font=\scriptsize] at (\w*\i+0.5*\w,#1-0.23) {\ifnum\i=#2 1\else 0\fi};}
  \draw (\w*8+0.35,#1) rectangle (\w*9+0.35,#1-0.46);
  \node[font=\scriptsize] at (\w*8.5+0.35,#1-0.23) {#3};}
\foreach \i in {0,...,7} \node[lbl] at (\w*\i+0.5*\w,0.17) {\i};
\node[lbl] at (\w*8.5+0.35,0.17) {side};
\vect{0}{1}{1}
\vect{-1.75}{4}{0}
\node[font=\scriptsize,anchor=west,align=left] at (\w*9+0.5,-0.23) {random order:\\sell at 1};
\node[font=\scriptsize,anchor=west,align=left] at (\w*9+0.5,-1.98) {Alice's order:\\buy at 4};
\draw[->] (\w*1.5,-0.52) -- (\w*4.5,-1.69);
\draw[->] (\w*8.5+0.35,-0.52) -- (\w*8.5+0.35,-1.69);
\node[draw,line width=0.9pt,fill=white,font=\scriptsize,inner sep=3pt] at (\w*5.9,-0.98) {masked order: add 3, flip};
\end{tikzpicture}
\caption{Submission of Alice's unit order at $N = 8$ levels. Validators hold shares of the random order (sell at $1$);
only Alice decodes it. She posts the 4-bit masked difference (add $3 \bmod 8$, flip side), and validators rotate their
shared table and flip the side bit locally.}\label{fig:ticket}
\end{figure}

\subsection{Multi-way digit search and cyclic range comparisons}\label{sec:search}

By~\eqref{eq:price}, $\ind{E(m) > 0} = \ind{m < \ps}$ at every level $m$, so every comparison bit opened by a binary or
$2^s$-way threshold search is uniquely determined by $\ps$ (Table~\ref{tab:search}), as in Bogetoft et
al.~\cite{bogetoft2008live}. To avoid $N - 1$ preprocessing products per slot, the search resolves $\ps$ digit by
digit from most significant ($j = 1$) to least significant ($j = \ell$). Entering a scaled digit $j$, validators hold
$\sh{\mathit{at}_o}$ (order $o$'s quantity matching all higher digits of $\ps$) and $\sh{\mathit{strict}_o}$ (order
$o$'s quantity strictly above $\ps$ on higher digits); they open $\mathit{at}_o - a_{o,j}$ and form
$\sh{\mathit{at}_o \ind{L_{o,j} = h}}$ linearly from the rotated scaled table. Each $2^s$-way step within digit $j$
tests $2^s - 1$ interior thresholds simultaneously and checks that the opened bits form a monotone prefix $1^\ast 0^\ast$.

\begin{table}[t]
\caption{Binary search across the two auctions of Figure~\ref{fig:books}. Hidden excess demands $E(m)$ differ at
$m = 4$; opened comparison bits $\ind{E(m) > 0} = \ind{m < \ps}$ are identical.}\label{tab:search}
\centering\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lrrrl@{}}
\toprule
Level $m$ & \multicolumn{2}{c}{$E(m)$, not opened} & Opened & Price range \\
 & Bob asks 5 & Bob asks 4 & $\ind{E(m)>0}$ & \\
\midrule
3 & $1$ & $1$ & 1 & $4\dots 7$ \\
5 & $-1$ & $-1$ & 0 & $4\dots 5$ \\
4 & $0$ & $-1$ & 0 & $4$ \\
\bottomrule
\end{tabular}
\end{table}

To test $v > 0$ on a shared integer $|v| \le \beta$ with $1 \le \beta$ and $2\beta + 1 \le P$ ($\beta = \max(B,1)Q$),
preprocessing supplies a uniform mask $\sh{r}$ split into two base-$\Lambda$ one-hot digit tables, with
$\Lambda = 2^{\lceil\log_2(P+1)/2\rceil}$. Validators open $c = v + r \bmod P$. Because $2\beta + 1 \le P$, $v \in
[1,\beta]$ holds if and only if $r = c - v$ lies in the cyclic interval $[c - \beta, c - 1] \bmod P$; setting
$a_+ = (c - 1 \bmod P) + 1$ and $a_- = c - \beta \bmod P$, this reduces to $\sh{r < a_+} - \sh{r < a_-}$ plus a public
wrap bit. Each threshold test $r < a_h\Lambda + a_l$ is a local sum of high-digit shares plus at most one Beaver
product~\cite{beaver1991efficient} between $\sh{\ind{r_h = a_h}}$ and the low-digit prefix sum, taking two rounds before
the sign itself is either opened (during price search) or kept shared (during fill clamping).

\begin{figure}[t]
\centering
% Who sends what in one batch, unit orders with inside-MPC fill clamping.
\begin{tikzpicture}[x=1cm,y=1cm]
\def\xo{0.75}\def\xc{4.1}\def\xv{7.45}
\foreach \x/\t in {\xo/Trader,\xc/Chain,\xv/Validators} {
  \node[draw,font=\scriptsize\bfseries,inner sep=3pt,fill=white] at (\x,0.1) {\t};
  \draw[black!40] (\x,-0.13) -- (\x,-9.75);}
\tikzset{m/.style={lbl,above=0.5pt,align=center},self/.style={draw,fill=white,align=center,font=\scriptsize,inner sep=2.5pt}}
\node[self,anchor=east] at (8.2,-0.75) {preprocessing: a random order and a mask $\rho$\\for each slot, comparison masks, triples};
\draw[->] (\xo,-1.95) -- node[m] {reservation: funding, root\\of the KEM ciphertexts} (\xc,-1.95);
\draw[->] (\xv,-2.35) -- node[m] {quorum's receipt} (\xc,-2.35);
\draw[->,densely dashed] (\xo,-2.95) -- node[m,pos=0.5,fill=white] {ML-KEM ciphertext, one to each validator} (\xv,-2.95);
\draw[->,densely dashed] (\xv,-3.6) -- node[m,pos=0.5,fill=white] {its shares of the slot's random order and mask} (\xo,-3.6);
\draw[->] (\xo,-4.4) -- node[m] {masked order $\Delta$, 9 bits,\\signed} (\xc,-4.4);
\draw[densely dotted,line width=0.8pt] (0,-4.8) -- (8.2,-4.8);
\node[lbl,fill=white] at (\xc,-4.8) {batch fixed; slot keys erased};
\node[self,densely dashed] at (\xo+0.2,-6.6) {offline};
\draw[->] (\xv,-5.75) -- node[m] {next digit:\\$\mathit{at}_o - a_{o,j}$ per order} (\xc,-5.75);
\draw[->] (\xv,-6.35) -- node[m] {$E(m)+r$} (\xc,-6.35);
\draw[->] (\xv,-6.85) -- node[m] {masked factors} (\xc,-6.85);
\draw[->] (\xv,-7.35) -- node[m] {signs $\ind{m<\ps}$} (\xc,-7.35);
\draw[decorate,decoration={brace,amplitude=3pt}] (\xc-0.1,-7.4) -- (\xc-0.1,-6.05) node[lbl,midway,left=4pt,align=right] {for each\\search step};
\node[self,line width=0.9pt] at (\xc,-7.8) {price $\ps$};
\draw[->] (\xv,-8.45) -- node[m] {inside-MPC clamp: masked openings} (\xc,-8.45);
\draw[->] (\xv,-8.95) -- node[m] {$z_o = x_o+\rho_o$ per order} (\xc,-8.95);
\draw[->] (\xc,-9.5) -- node[m] {reads its fill $x_o = z_o-\rho_o$} (\xo,-9.5);
\end{tikzpicture}
\caption{One batch of unit orders with inside-MPC fill clamping. Solid arrows denote public chain broadcasts; dashed
arrows denote private ML-KEM messages. After batch fixation, traders are offline and every validator round opens only
uniformly masked values or output-determined bits.}\label{fig:flow}
\end{figure}

\subsection{Inside-MPC telescoped block-search fill clamping}\label{sec:clamp}

\para{The multi-unit sandwich leak and why clamping telescopes in $O(\sqrt{B})$ comparisons.} An earlier design
returned $z_o = \ind{L_o = \ps}\, q_o \turn_o + \rho_o$ and left clamping $\min(\max(\turn_o, 0), q_o)$ to the trader's
client. Because slots are reserved publicly before orders exist, an adversary can bracket a victim's Slot~1 between two
1-unit buy orders at $\ps$ in Slots~0 and~2: against $7$ units supplied at price $0$ and a victim buying $q \in
\{1,\dots,7\}$ units at $\ps = 5$, the adversary's two slots decoded $\turn_0 = 7$ and $\turn_2 = 6 - q$, exposing
$q = 7 - \turn_2 - 1$ \emph{exactly} even when $q \in \{6,7\}$ gave Slot~2 zero fill ($\turn_2 = 0$ vs.\ $\turn_2 = -1$).
Clamping inside MPC eliminates this leak without paying $O(B)$ expensive multi-unit range comparisons for two geometric
reasons: first, consecutive clamped residuals telescope---$\max(R_k, 0) - \max(R_{k+1}, 0)$ equals the exact rationed
fill $\min(\max(R_k, 0), q)$ whenever $R_{k+1} = R_k - q$ and vanishes whenever $q = 0$; second, $R_0 \ge R_1 \ge
\dots \ge R_{m-1}$ is non-increasing, so its positivity bits form a single step $1^\ast 0^\ast$ whose unique turning
block of width $s = \lceil\sqrt{m}\rceil$ is isolated in $\approx 2\sqrt{m}$ hidden comparisons.

Concretely, after $\ps$ is found, validators hold $\sh{\mathit{strict}_o} = \sh{q_o\ind{L_o > \ps}}$,
$\sh{\mathit{at}_o} = \sh{q_o\ind{L_o = \ps}}$, supply $\sh{\mathit{sup}_o} = \sh{q_o\varsigma_o}$, and the unscaled
side bit $\sh{\varsigma_o}$. They split marginal units by side via one Beaver product per live order:
\[
  \sh{y_o^{\mathrm{sell}}} = \sh{\mathit{at}_o}\cdot\sh{\varsigma_o}, \qquad
  \sh{y_o^{\mathrm{buy}}} = \sh{\mathit{at}_o} - \sh{y_o^{\mathrm{sell}}}.
\]
Starting from $\sh{\mathit{left}} = \sum_o (\sh{\mathit{sup}_o} - \sh{\mathit{strict}_o})$, validators assemble the
length-$m$ ($m = 2B$) non-increasing residual sequence $\sh{R_0},\dots,\sh{R_{2B-1}}$ by subtracting
$\sh{y_o^{\mathrm{buy}}}$ for $o = 0,\dots,B-1$ and then $\sh{y_o^{\mathrm{sell}}}$ for $o = B-1,\dots,0$. At
equilibrium $R_{2B} = \lft - \Beq(\ps) - \Aeq(\ps) \le 0$, so $M_{2B} = \max(R_{2B},0) = 0$ requires no computation
(\isa{nothing\_left\_at\_equilibrium}).

Partitioning $0,\dots,m-1$ into $c = \lceil m/s\rceil$ blocks of width $s = \lceil\sqrt{m}\rceil$, validators run four
hidden-sign stages (\texttt{turning.rs}):
\begin{enumerate}
\item Compare each block head $\sh{R_{js}}$ against $0$ without opening the sign to obtain $\sh{u_j} = \sh{\ind{R_{js} > 0}}$
  for $j < c$ (setting $u_c = 0$), and set $\sh{e_j} = \sh{u_j} - \sh{u_{j+1}}$, which is one-hot at the unique block
  where $R$ ceases to be positive.
\item Multiply $\sh{P_k} = \sh{e_{\lfloor k/s\rfloor}}\cdot\sh{R_k}$ for $k < m$, and sum aligned offsets
  $\sh{\bar{R}_q} = \sum_{j:\,js+q < m} \sh{P_{js+q}}$ for $q \in \{1,\dots,s-1\}$.
\item Compare each $\sh{\bar{R}_q}$ against $0$ without opening to obtain $\sh{v_q} = \sh{\ind{\bar{R}_q > 0}}$ for
  $1 \le q < s$.
\item Compute every clamped residual $M_k = \max(R_k, 0)$ via at most two products per slot (\isa{clip} in
  \isa{Function\_Release\_Clamp}):
\begin{equation}\label{eq:clip}
  \sh{M_k} = \sh{u_{j+1}}\cdot\sh{R_k} +
  \begin{cases}
    \sh{P_k} & \text{if } q = 0,\\
    \sh{v_q}\cdot\sh{P_k} & \text{if } q > 0,
  \end{cases}
\end{equation}
  where $j = \lfloor k/s\rfloor$ and $q = k \bmod s$ (omitting $\sh{u_{j+1}}\cdot\sh{R_k}$ on the last block $j = c-1$).
\end{enumerate}
Order $o$'s post-clearing holding is then assembled linearly and opened under its private pad $\rho_o$:
\begin{equation}\label{eq:telescope}
\begin{aligned}
  \sh{x_o} = \sh{\mathit{strict}_o} &+ (\sh{M_o} - \sh{M_{o+1}}) \\
                                    &+ (\sh{M_{2B-1-o}} - \sh{M_{2B-o}}),
\end{aligned}
\end{equation}
publishing $z_o = x_o + \rho_o$. Trader $o$ recovers $x_o = z_o - \rho_o \bmod P$. In the sandwich scenario above, the
adversary's two flanking orders now decode $(1, 1)$ for $q \in \{1,\dots,5\}$ and $(1, 0)$ for $q \in \{6, 7\}$---only
their own binary fills.

\subsection{\texorpdfstring{Pre-committed $\F_{8191^{13}}$ certificate, preprocessing, and QROM security}{Pre-committed F\_\{8191\^13\} certificate, preprocessing, and QROM security}}\label{sec:cert}

\para{Why the equilibrium check lives in $\F_{8191^{13}}$ over pre-committed coins.} If offline synchrony fails and an
honest validator is excluded at $n = 3f+1$, or if one audits the online engine against malformed stock outside the
preprocessing assumptions, an adversary might attempt to corrupt fill shares. Checking conservation and per-order
optimality with weights in the 13-bit base field $\F_{8191}$ lets a nonzero violation cancel with probability
$1/8190 \approx 2^{-13}$, while drawing weights via commit--reveal lets $f$ last-revealing validators withhold selectively
to grind $2^f$ challenges ($2^{33}$ at $n = 100$). Instead, preprocessing deals $\theta_{\mathrm{c}} = \lceil 256/\lfloor\log_2 P\rfloor\rceil = 22$
degree-$f$ random coin sharings before any order exists. Opening them only once the honest shares of all fills are fixed
yields a seed $\sigma \in \F_P^{22}$ that no $f$ validators can bias or predict (any $2f+1$ shares correct $f$ errors),
and a generator $G$ (SHAKE256 keyed with a 512-bit sponge capacity and rejection sampling) expands $\sigma$ into nonzero weights
$\gamma_0,\gamma_1,\dots,\gamma_B$ in the degree-13 extension $\K = \F_{8191}[X]/(X^{13}-g) \cong \F_{8191^{13}}$, at a
broadcast cost of 13 base-field limbs ($169\text{ bits} = 22$\,B packed per validator).

\para{Where the soundness error comes from.} A nonzero violation $e_i$ multiplied by a uniform $\gamma_i \in \K^\times$ is
uniform on $\K^\times$, so the remaining terms cancel it with probability at most
$(8191^{13}-1)^{-1} \approx 2^{-169}$. Because the deployed weights are expanded deterministically from $\sigma \in \F_{8191}^{22}$ ($8191^{22} \approx 2^{286}$ seeds), replacing $G(\sigma)$ by
uniform weights adds one term: in the standard model the advantage $\Adv^{\mathrm{prg}}_G$ of a distinguisher
that computes the violation and evaluates~\eqref{eq:cert}; if $G$ is a classical random oracle queried
$q$ times before the coins open, $q/8191^{22} \approx q\,2^{-286}$ (so the bound remains $2^{-169}$ up to $q \approx 2^{116}$); and against $q_{\mathrm{q}}$ quantum random-oracle queries before the coins open, $2q_{\mathrm{q}}/8191^{11} \approx q_{\mathrm{q}}\,2^{-142}$ ($2^{-78}$ at $q_{\mathrm{q}} = 2^{64}$, Theorem~\ref{thm:correct}(f)).

In certified unit-order mode, validators compute the $B$ optimality products
$\sh{d_o} = (\sh{x_o} - \sh{\mathit{strict}_o})(\sh{\mathit{at}_o} - \sh{x_o} + \sh{\mathit{strict}_o})$ in the round of the
22 coin openings, locally accumulate the 13 extension-field limbs of
\begin{equation}\label{eq:cert}
  \sh{\mathit{cert}} = \gamma_0 \sum_{o=0}^{B-1}\bigl(\sh{x_o} - \sh{\mathit{sup}_o}\bigr)
  + \sum_{o=0}^{B-1} \gamma_{o+1}\,\sh{d_o},
\end{equation}
and open all 13 limbs of $\sh{\mathit{cert}} \in \F_{8191^{13}}$ before releasing $z_o = x_o + \rho_o$, aborting the batch if any limb is nonzero.

\begin{table}[t]
\caption{Classification of every opened value in single-good clearing under the opening invariant.}\label{tab:openings}
\small
\begin{tabularx}{\columnwidth}{@{}>{\RR}p{0.44\columnwidth}>{\RR}X@{}}
\toprule
Opened value & Designated mask, or determining output \\
\midrule
$\Delta_o$ of an honest trader & slot's random order $(\lambda_o, \beta_o, r_o)$ \\
$\mathit{at}_o - a_{o,j}$ between digits & slot's fresh digit scalar $a_{o,j}$ \\
$c = v + r$ in search or clamp & comparison table's uniform $r$ \\
$x - a,\ y - b$ of a Beaver product & triple's uniform $(a, b)$ \\
22 beacon coins (certified mode) & fresh degree-$f$ coin sharings \\
$z_o = x_o + \rho_o$ of honest trader & slot's output pad $\rho_o$ \\
\midrule
search sign at tested level $m$ & $\ind{m < \ps}$ \\
13 limbs of $\mathit{cert} \in \F_{8191^{13}}$ & $0^{13}$ at every valid equilibrium \\
$z_o$ of a corrupt trader & its own clamped fill $x_o$ and pad $\rho_o$ \\
\bottomrule
\end{tabularx}
\end{table}

\para{Triangular privacy, active preprocessing, and QROM transfer.} Ordering Table~\ref{tab:openings} chronologically,
every masked opening adds a fresh uniform secret used nowhere else to a function of the orders and earlier secrets,
forming an invertible triangular bijection over $\F_P^M$, while every remaining opening is fixed by $(B, R, \ps)$ and
corrupt traders' own $(x_o, \rho_o)$. Hence a simulator knowing only the ideal outputs reproduces the joint view of up
to $f$ malicious validators and any corrupt traders with statistical distance $0$ under ideal preprocessing
(Result~\ref{res:privacy}). Offline preprocessing generates all random orders, digit tables (via quadratic-residue bit
sampling $b = (1 + x/\sqrt{x^2})/2$), and triples using Damg{\aa}rd--Nielsen degree-$2f$ products~\cite{damgard2007scalable}
verified at the end by a 4-level Goyal--Song degree-$f$ folded product check~\cite{goyal2020malicious} over $\F_{8191^{13}}$
($d = 9$ over $\F_{524287^9}$ for blocks), with per-attempt ML-KEM-768 encrypted relay pairs and full deterministic seed
replay convicting any deviator or forced square shortage within at most $f(f+1)$ failed attempts (Result~\ref{res:built}).
Erasing attempt seeds at preprocessing end, slot keys at batch fixation, and stock shares via a heap-zeroing allocator
at batch end yields post-preprocessing adaptive security via lazy sampling of linear functionals. Against quantum
random-oracle queries (QROM), the online clearing core uses no random oracle and transfers verbatim by classical game
equality; the committed ML-KEM-768 reply channel transfers via tight adaptive reprogramming~\cite{grilo2020reprog} and
semi-classical one-way-to-hiding~\cite{ambainis2018o2h} directly to K-PKE IND-CPA with $O(\sqrt{d\cdot\Adv})$ loss
(statistical term $\approx 2^{-56.5}$ at $2^{64}$ queries~\cite{arlynx2026silent}); and online beacon coins are
information-theoretic sharings whose SHAKE256 weight expansion incurs additive QROM error
$2q_{\mathrm{q}}P^{-\theta_{\mathrm{c}}/2} \approx q_{\mathrm{q}}\,2^{-142}$ (Theorem~\ref{thm:correct}(f)), leaving only
the offline commit--reveal audit challenges ($\theta = 11$) subject to Grover quadratic search $4(d+2)(d+1)P^{-\theta}$
unless paired with online commitment extraction~\cite{don2021extract} or doubled audit count $\theta$.

\section{Coupled conversion books and the unimodular boundary}\label{sec:multigood}

\subsection{\texorpdfstring{Tropical walls, Minkowski zonotopes, and the $\det = 2$ boundary}{Tropical walls, Minkowski zonotopes, and the det = 2 boundary}}\label{sec:unimodular}

\para{Why whole-unit multi-good clearing requires unimodular wall normals.} In $K$-good price space, a trader's
quasilinear valuation $u_o(x) - \langle p, x\rangle$ partitions $\mathbb{R}^K$ along a tropical hypersurface of
indifference walls~\cite{baldwin2019understanding,tran2017tropical}; crossing a wall changes optimal demand by an
integer vector in the venue's permitted demand type $D \subset \Z^K$. Where several orders' walls intersect, the convex
hull of aggregate demand is the Minkowski sum of their individual indifference segments---a lattice zonotope spanned by
those wall normals---while indivisible unit fills can realize only integer combinations of segment endpoints. By the
Baldwin--Klemperer Unimodularity Theorem~\cite{baldwin2019understanding,tran2017tropical} (and its dynamic counterparts~\cite{murota2022dca,fujishige2025universal}),
every integer supply inside that zonotope is reachable for every finite profile of concave valuations of type $D$ if
and only if $D$ is \emph{unimodular} (every linearly independent $K$-subset has determinant $\pm 1$); whenever a basis
in $D$ has $|\det| \ge 2$, the parallelepiped encloses $|\det|-1$ interior integer supply points at which no Walrasian
equilibrium exists at any price.

The sharpest failure appears already for $K = 2$ outcomes, $\mathsf{YES}$ and $\mathsf{NO}$:
\begin{enumerate}
\item Ann wants one claim of either outcome---valuing $\mathsf{YES}$ at $40$ and $\mathsf{NO}$ at $30$---so her
  diagonal indifference wall $p_{\mathsf{YES}} - p_{\mathsf{NO}} = 10$ has normal $(1, -1)$.
\item Bo holds one complete set $(\mathsf{YES}, \mathsf{NO})$, which he merges for $50$ whenever
  $p_{\mathsf{YES}} + p_{\mathsf{NO}} \le 50$, giving wall normal $(1, 1)$.
\item Together $\det\bigl(\begin{smallmatrix}1 & 1\\ -1 & 1\end{smallmatrix}\bigr) = 2$: at supply $(1, 1)$, minimizing
  the dual Lyapunov function $g(p) = \langle p, s\rangle + \sum_o f_o(p)$ attains $60$ uniquely at $p = (30, 20)$,
  where Ann demands $\{(1,0),(0,1)\}$ and Bo demands $\{(0,0),(1,1)\}$, leaving aggregate demand
  $\{(1,0),(0,1),(2,1),(1,2)\}$ with a hole right at $(1, 1)$ and best integral welfare $50$.
\item Replacing Ann's either-or bid by two separate single-outcome limit orders ($40$ for $\mathsf{YES}$, $30$ for
  $\mathsf{NO}$) restores normals $\{e_1, e_2, (1,1)\}$ of determinant $\pm 1$, and $231$ integer price vectors clear
  the book.
\end{enumerate}

Conversely, on an ordered partition of $K$ outcomes, the set of \emph{all consecutive interval baskets}---every single
claim $e_i$, every contiguous range $\sum_{a=i}^j e_a$, and the complete set $\mathbf{1} = (1,\dots,1)$---is a
\emph{maximal unimodular demand type}~\cite{baldwin2019understanding}: under the upper-triangular basis change to
cumulative claims $c_k = \ind{\text{outcome} \le k}$, each interval basket $c_j - c_{i-1}$ becomes a strong-substitutes
edge $e_j - e_{i-1}$ on a network matrix, and adjoining any further primitive vector in $[-3,3]^3$ or $[-2,2]^4$
destroys unimodularity (Table~\ref{tab:markets}).

\para{Why consecutive ones force determinant $0$ or $\pm 1$.} Write the order language as a matrix with one row per
good, in outcome order, and one column per basket: a single claim, a contiguous range, and the complete set each put
one unbroken run of ones in their column. Subtracting from every row the row above it preserves the determinant and
replaces a run on rows $l,\dots,r$ by a single $+1$ in row $l$ and a single $-1$ in row $r+1$ (none if the run reaches
the last row), so every column becomes one arc of a directed graph whose nodes are the rows. A square matrix of arcs
has determinant in $\{-1, 0, 1\}$ by induction on its size: a zero column gives $0$; a column with a single nonzero
entry is expanded along, leaving a smaller matrix of arcs; and if every column carries both a $+1$ and a $-1$, the rows
sum to the zero vector. Deleting goods or baskets keeps the structure, because a run restricted to a subset of the rows
is still a run in that subset's order. Every square submatrix of the demand matrix therefore has determinant $-1$, $0$
or $1$ for any number of goods, which is total unimodularity of interval and network
matrices~\cite[\S19.3]{schrijver1986theory}; Ann's either-or normal $(1,-1)$ has entries of both signs, is not a run,
and with Bo's complete set gives determinant $2$. Both facts are machine-checked in Lean~4 for every $K$ and every
$m \times m$ submatrix (Result~\ref{res:cert}; \lean{network\_incidence\_det\_tu},
\lean{interval\_complete\_set\_tu}, \lean{ann\_bo\_not\_tu}).

The same differencing makes whole-unit clearing of this language a network problem. Taking differences of the
per-good clearing equations turns welfare maximization into a minimum-cost flow on the \emph{prefix network} with nodes
$0,\dots,K$: an order for basket $[l, r]$ is an arc $l \to r+1$ whose capacity is its quantity and whose cost is minus
its limit, free disposal of good $k$ is an arc $k \to k+1$ of cost zero, and minting or merging a complete set is an
arc between $K$ and $0$ at cost $\pm R_s$. An integral optimal flow is an allocation in whole units, and integral
optimal node potentials $\Phi_j$ are the cumulative prices $p_0 + \dots + p_{j-1}$. Our reference solver
(\texttt{solve\_unimodular\_equilibrium}) computes both in exact integer arithmetic. It works on an opened book: it is
the computation that the certificate of Section~\ref{sec:semvm} checks, whereas the protocols of
Sections~\ref{sec:coupled} and~\ref{sec:trees} find an equilibrium of such a book under shares, without opening it.

\begin{table}[t]
\caption{Multi-good market structures on and across the unimodular boundary ($n = 100$, $1{,}000$ unit orders,
$T = 256$ levels unless noted). Unimodularity of the first and third rows is machine-checked for every $K$
(Result~\ref{res:cert}).}\label{tab:markets}
\footnotesize\setlength{\tabcolsep}{3.5pt}
\begin{tabularx}{\columnwidth}{@{}>{\RR}p{0.36\columnwidth}c>{\RR}X@{}}
\toprule
Market language & Unimodular & Leak-free protocol and per-validator cost \\
\midrule
$K$ single-claim books + complete-set mint/merge & yes ($\det = \pm 1$) & scalar $\ys$-search + hidden base-price count: $7.2$\MB{} ($K=8$, fan~1, \emph{measured}) \\
Zonal network / storage on a tree of capped links & yes (network) & leaf-to-root staircase clamp: $\approx 53$\kB{} per link (\emph{derived}) \\
Consecutive interval baskets ($K = 3, 4$) & yes (maximal) & nested cumulative-potential elimination: $\approx 0.3$ / $4.5$\MB{} (\emph{derived}) \\
Two-good either-or bids & yes ($e_1 - e_2$) & 3-vector pegged inner search: $\approx 10$\MB{} (\emph{design}) \\
\midrule
Either-or across $K$ outcomes + complete sets & no ($\det = K$) & integral equilibrium fails (Ann/Bo counterexample) \\
Meshed DC loop flows in indivisible lots & no ($\det = 3$) & loses integrality; convex LP only when divisible \\
Start-up cost / min-output unit commitment & non-concave & outside Walrasian duality \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{\texorpdfstring{Leak-free scalar $\ys$-search and hidden base-price counting}{Leak-free scalar y*-search and hidden base-price counting}}\label{sec:coupled}

\para{Why complete-set coupling collapses to a 1D search with hidden inner prices.} In general multi-good books, running
Murota's steepest ascent~\cite{murota2022dca} over public price queries leaks counterfactual prices---specifically, step
$k$ reveals the least clearing prices under a uniform price cap $k$, distinguishing books that share the same final
equilibrium $p^\star$. When $K$ single-good books are coupled by a venue facility that mints and merges complete sets
$\mathbf{1}$ for $R_s < T$ units of money in either direction, however, conservation forces one common integer quantity
$y \in [-U, U]$ ($y > 0$ minted, $y < 0$ merged, $U \le BQ$) into every book's supply $S_i + y$. Each book's clearing
prices at flow $y$ form a contiguous interval $[\mathrm{lo}_i(y), \mathrm{lo}_i(y-1)]$ (provided unsold minted claims
enjoy \emph{free disposal at price $0$}), so the sum $\Phi(y) = \sum_{i=1}^K \mathrm{lo}_i(y)$ is a single
non-increasing staircase whose intervals $[\Phi(y), \Phi(y-1)]$ tile the axis across $R_s$. Counting $\mathrm{lo}_i(y)$
\emph{under shares} without opening it lets the committee test only $\ind{\Phi(y) > R_s} = \ind{y < \ys}$---bits
uniquely determined by $\ys$---and prevents leaking the counterfactual base price $\mathrm{lo}_i(\ys)$ whenever slack
raises $p_i^\star$ above $\mathrm{lo}_i(\ys)$.

Formally, in our implemented coupled protocol (\texttt{goods.rs}, Result~\ref{res:coupled}), each slot names its book
$i \in \{0,\dots,K-1\}$ and holds one undecomposed $T$-level indicator table so every excess demand
$\sh{E_i(m)} = \sh{D_{i,>}(m) - S_i}$ is affine in the shares. Book $i$ clears at price $p_i$ under $y$ minted sets if
$S_i + y \ge 0$, $D_{i,>}(p_i) \le S_i + y$, and either $S_i + y \le D_{i,\ge}(p_i)$ or $p_i = 0$ (free disposal at
zero price, without which a book whose total demand is smaller than $S_i + y$ has no clearing price; in 44 of 120
random test books units remain unsold at $p_i = 0$). Under this rule, book $i$ clears at $p_i$ if and only if
$\mathrm{lo}_i(y) \le p_i \le \mathrm{lo}_i(y-1)$, where
\[
\begin{aligned}
  \mathrm{lo}_i(y) &= \min\{\,p < T : D_{i,>}(p) \le S_i + y\,\} \\
                   &= \sum_{m=0}^{T-1}\ind{E_i(m) - y > 0}
\end{aligned}
\]
($\mathrm{lo}_i(y) = T$ if $S_i + y < 0$). Because $E_i(m) - y$ is non-increasing in $m$, applying the hidden block
search of Section~\ref{sec:clamp} (\texttt{Turning::positives}) to $\sh{E_i(0) - y},\dots,\sh{E_i(T-1) - y}$ yields
$\sh{\mathrm{lo}_i(y)} = s\sum_{j} \sh{u_{j+1}} + \sum_j \sh{e_j} + \sum_q \sh{v_q}$ in $O(\sqrt{T})$ hidden
comparisons with zero opened signs.

The protocol runs a $2^{\mathrm{fan}}$-way search over $y \in [-U, U]$, opening only
$\ind{\sum_i \mathrm{lo}_i(y) > R_s} = \ind{y < \ys}$ to locate $\ys = \min\{y : \Phi(y) \le R_s\}$. At $\ys$, one
batched block search over $2K$ sequences computes hidden $\sh{\mathrm{lo}_i(\ys)}$ and $\sh{\mathrm{lo}_i(\ys-1)}$. To
select the canonical lexicographically greatest price vector on $\prod_i [\mathrm{lo}_i(\ys), \mathrm{lo}_i(\ys-1)] \cap
\{\sum_i p_i = R_s\}$, validators distribute $\sh{\mathit{slack}} = R_s - \sum_i \sh{\mathrm{lo}_i(\ys)}$ across goods
$0,\dots,K-1$ using $K - 1$ hidden comparisons on $\sh{\mathit{slack} - W_i}$ (where
$W_i = \sum_{i'<i}(\mathrm{lo}_{i'}(\ys-1) - \mathrm{lo}_{i'}(\ys))$) and open only the final prices
$p_i^\star = \mathrm{lo}_i(\ys) + M_i - M_{i+1}$. Each book's fills are then computed by the side-aware clamp of
Section~\ref{sec:clamp} at supply $S_i + \ys$, appending one $(2B_i+1)$-st residual entry per book to account for
free-disposal leftovers at $p_i^\star = 0$.

\para{Information revealed by $(p^\star, \ys)$.} Beyond one good, $\ys$ is a joint aggregate of all $K$ books: whenever
$\ys \ne 0$, at least $|\ys|$ units traded in every book with $p_i^\star > 0$, so trade-existence hiding holds strictly
at $\ys = 0$. Moreover, because $\sum_i p_i^\star = R_s$, a trader who shifts demand in book $i$ over repeated batches
perturbs $\ys$ and through it probes the staircases of books $j \ne i$.

\subsection{Capacity-limited transmission trees and two-good either-or bids}\label{sec:trees}

\para{Why projected slopes and tree links avoid exponential grid blowup.} Partial minimization of an $L^\natural$-convex
Lyapunov function $g(p)$ over all coordinates except $p_i = m$ yields a 1D convex projection $h_i(m) = \min_{p:\,p_i=m} g(p)$
whose discrete slope satisfies $\ind{h_i(m+1) < h_i(m)} = \ind{m < p_i^\star}$~\cite{murota2022dca}. Leak-free
multi-good clearing is therefore variable elimination under shares, whose cost scales with the treewidth of the
coupling graph rather than the $T^K$ price grid. When $Z$ zones (or time periods coupled by lossless storage) form a
tree connected by lossless links $e = (c, \mathrm{parent}(c))$ of public capacity $c_e$, adding link utility
$c_e |p_c - p_{\mathrm{parent}(c)}|$ simply \emph{clamps} child $c$'s aggregate excess-demand staircase $F_c(t)$ to
$[-c_e, c_e]$ (Lemma~\ref{lem:link}): two hidden digit searches per link locate its saturation thresholds
$(\theta_{\mathrm{hi}}, \theta_{\mathrm{lo}})$ on the way up, the root clears by a standard 1-good search, and each
child's price opens on the way down as $\mathrm{clamp}(p_{\mathrm{parent}}^\star, \theta_{\mathrm{hi}}, \theta_{\mathrm{lo}})$
at $\approx 53$\kB{} per validator per link ($26$ hidden comparisons and $\approx 1{,}250$ products, $\sim 8\%$ of a
1-good batch). Because maps $x \mapsto \mathrm{clamp}(x + d, \ell, u)$ close under composition associatively, chains of
temporal storage links also admit $O(\log Z)$-depth parallel prefix scans. For trader-level two-good either-or bids
$(b_1, b_2)$, sharing three 1-hot vectors for $b_1$, $b_2$, and $b_2 - b_1$ lets an outer public search on $p_1 = m$
evaluate inner pegged demand $D_2(m, t)$ via one digit-scaled lookup per order ($\approx 10$\MB{} for $1{,}000$ orders),
whereas unrestricted $K$-good either-or bids couple all $\binom{K}{2}$ pairs simultaneously and incur $O(12^{K-1})$
nested hidden searches.

\section{Shielded pool settlement and duality certificates}\label{sec:settlement}

\subsection{Typed JoinSplit deposits, off-MPC share binding, and netted payouts}\label{sec:joinsplit}

\para{Why settlement links to shares via off-MPC salted leaves rather than MPC hashing.} On a transparent ledger,
locking $L_o q_o$ money for a buy or $q_o$ lots for a sell exposes side, quantity, and limit before clearing begins.
Funding orders from a multi-asset shielded JoinSplit pool hides assets and amounts inside hash-based note commitments,
but computing Keccak-$p[1600,12]$ inside $\F_P$ Shamir MPC would require $\approx 9\times 10^4$ field multiplications
per permutation ($\sim 2\times 10^8$ products per $1{,}000$-order batch). Instead, the trader creates a typed deposit
note before reserving a slot and proves off-chain ($\mathsf{BIND}$) that $n$ salted share leaves match a degree-$f$
polynomial pair encoding the same order as its public masked difference $\Delta_o$; once $2f+1$ validators check their
own leaves, $f+1$ honest confirmations pin both polynomials without adding a single gate to the MPC clearing.

Crate \texttt{pqois-clearing} implements the settlement state machine over note commitments, 184-byte deposit terms,
slot admission, the explicit live list $M_b$, per-asset vault accounting, and executable relation checkers for
$\mathsf{BIND}$, $\mathsf{SETTLE}$, and $\mathsf{REFUND}$ (\texttt{verify\_bind\_relation},
\texttt{verify\_settle\_relation}, \texttt{verify\_refund\_relation}); circuit word counts below give analytical trace
sizes for Section~\ref{sec:semvm}'s proving backend (Result~\ref{res:settle}). The underlying pool stores all
assets in one depth-12, 4-ary Merkle tree of commitments
$\mathsf{note5Commit}(A, w, \omega, \mathsf{app\_tag}, s)$ hashed in one 135-byte TurboSHAKE256 block; standard
2-in-2-out JoinSplits enforce $\mathsf{app\_tag} = 0$ on inputs and hide the asset whenever public withdrawal and fee
are zero (measured in LiteSVM at $268{,}890$\,B proof size, $145$ stage packets, and $39.23$M Solana compute units).

For market $\mathit{mid}$ and batch $b$, Alice or Bob prepares terms $T = (\mathit{mid}, b, \kappa, L_o, q_o, \varsigma_o, \eta_o, \omega_o, \sigma_M, \sigma_G)$
(184\,B), where $\kappa \in \F_P$ is a random blinding pad, $\eta_o$ is the hash of the slot's one-time admission key,
and $(\omega_o, \sigma_M, \sigma_G)$ fix payout ownership and salts.
\begin{enumerate}
\item \emph{Deposit.} The trader executes a zero-fee JoinSplit outputting deposit note $D$ with commitment $\mathit{cm}_D$,
  typed tag $\mathsf{termsTag}(T)$, worst-case collateral $w(L_o, q_o, \varsigma_o)$ ($\pi(L_o)q_o$ money if
  $\varsigma_o = 0$; $u q_o$ goods if $\varsigma_o = 1$), and asset $A(\varsigma_o)$, then reserves slot $o$ naming
  funding reference $\mathit{cm}_D$.
\item \emph{Share binding ($\mathsf{BIND}$).} After decoding the validators' packed answer polynomials $\Phi_0$ (random
  order) and $\Phi_1$ (pad $\rho_o$), the trader appends $\hat{\kappa}_o = \kappa - \rho_o \bmod P$ and the 4-ary root
  $R_o$ of $n$ leaves $\ell_j = H(b, o, j, \Phi_0(\alpha_j), \Phi_1(\alpha_j), s_j)$ ($s_j$ derived from validator $j$'s
  ML-KEM shared secret) to its order string ($+34$\,B: $128$\,B unit, $130$\,B block), sending $(\ell_1,\dots,\ell_n, \pi_{\mathrm{bind}})$
  off-chain. Proof $\pi_{\mathrm{bind}}$ ($\approx 66$K words, $2^{17}$-word trace, estimated $82$--$186$\kB{}) proves
  $\deg \Phi_0, \deg \Phi_1 \le f$, exact inversion of $\Delta_o$ and $\hat{\kappa}_o$ against $T$, worst-case funding
  $(A, w)$ in $\mathit{cm}_D$, and $T.\eta = \eta_o$. Validator $j$ verifies $\pi_{\mathrm{bind}}$, finalized pool
  membership of $\mathit{cm}_D$, and $\ell_j$ against its own shares; $2f+1$ signed confirmations admit slot $o$.
\item \emph{Clearing and payout ($\mathsf{SETTLE}$ / $\mathsf{REFUND}$).} Clearing runs unchanged, certifying result
  record $\mathsf{RES}_b = (\mathit{mid}, b, \ps, B, h(M_b))$ over the ordered live list
  $M_b = [(o, \mathit{cm}_D, z_o, \hat{\kappa}_o)]$. On the pool chain, the trader proves $\mathsf{SETTLE}$ ($\approx 6.3$K
  words, $18$ Keccak calls): it opens $\mathit{cm}_D$, recovers $x_o = z_o + \hat{\kappa}_o - \kappa \bmod P$ and net
  trade $\delta_o = x_o - \varsigma_o q_o$, and mints two standard $\mathsf{app\_tag}=0$ notes for $\omega_o$ holding
  $(1-\varsigma_o)\pi(L_o)q_o - \pi(\ps)\delta_o$ money and $\varsigma_o u q_o + u\delta_o$ goods. Because
  $\sum_o x_o = S = \sum_o \varsigma_o q_o$, net flows cancel across the batch ($\sum_o \delta_o = 0$) with zero tokens
  leaving pool vaults.
\end{enumerate}

\subsection{\texorpdfstring{Conservation invariants and the $f$-threshold solvency boundary}{Conservation invariants and the f-threshold solvency boundary}}\label{sec:solvency}

\para{Three structural invariants and why hash commitments bound solvency at $f$.} Three subtle ledger failures arise if
shielded exits rely on unverified terms or opaque roots: an unconfirmed zero-value deposit whose terms claim a large
order could drain vaults on refund; a front-runner naming someone else's public $\mathit{cm}_D$ could lock out its owner
if duplicate references are rejected on sight; and a corrupt $>f$ committee posting roots over an empty or unsorted tree
could leave deposits with neither a membership nor a non-membership exit. Our settlement rules enforce three invariants
that close all three attacks, while characterizing the exact $f$-threshold solvency limit:
\begin{itemize}
\item \emph{Note-verified $\mathsf{REFUND}$ and face-checked $\mathsf{SETTLE}$.} $\mathsf{SETTLE}$ re-verifies
  $A = A(T.\varsigma)$ and $w = w(T)$ inside its own circuit, while $\mathsf{REFUND}$ mints one note carrying the
  deposit note's \emph{own} committed $(A, w)$ and ignores $T$'s order fields, so unconfirmed dust deposits can never
  mint value.
\item \emph{Non-blocking $\mathit{holder}$-bound references.} Any number of reservations may reference $\mathit{cm}_D$;
  consensus admits only the \emph{first confirmed} slot for $\mathit{cm}_D$. Because confirmation requires
  $\mathsf{BIND}$---which requires $\mathit{cm}_D$'s opening and $T.\eta = \eta_o$---a squatter's slot never confirms
  and never blocks the rightful owner.
\item \emph{Explicit live-deposit list $M_b$.} Anyone posts the entries of $M_b$ ($\approx 38$\,B per live slot, $38$\kB{}
  for $1{,}000$ orders) checked against $h(M_b)$ before deadline $T_{\mathrm{res}} + T_{\mathrm{post}}$ to mark $b$
  \emph{resolved}; otherwise $b$ becomes \emph{dead}. Lookup in $M_b$ guarantees that \emph{every} deposit has exactly
  one valid exit against an arbitrary committee: $\mathsf{SETTLE}$ if its batch is resolved and it is listed with its
  worst-case collateral, and $\mathsf{REFUND}$ otherwise, including when a committee lists a deposit that never passed
  $\mathsf{BIND}$.
\item \emph{Exact $f$-threshold solvency boundary.} With $\le f$ corrupt validators, $f+1$ honest confirmers and signers
  enforce $\sum_o \delta_o = 0$, preserving exact per-asset vault conservation (Result~\ref{res:settle}). Above $f$
  corrupt validators, an honest trader still trades strictly within its own limit order at the certified $\ps$, but pool
  solvency in the market's two assets is \emph{not} protected: if a batch holds one honest seller ($L_0 = 1, q_0 = 1$)
  and zero buyers ($\ps = 0$), a corrupt quorum certifying $\ps = N - 1$ lets that seller legitimately claim
  $\pi(N-1)$ money via $\mathsf{SETTLE}$ with $\delta_0 = -1$ against unpaid vault reserves. Bounding damage above $f$
  without homomorphic note commitments requires public per-batch vaults that disclose the multiset of $\delta_o$.
\end{itemize}

\para{Why conservation reduces to netting.} Assign every unspent note a claim per asset: an ordinary note claims its
face; a deposit claims its own face $(A, w)$ until its batch is resolved with the deposit in $M_b$ and holding its
worst-case collateral, and its $\mathsf{SETTLE}$ payout from then on. Shielding adds the same amount to a vault and to
the claims. A deposit splits a note, $\mathsf{SETTLE}$ and $\mathsf{REFUND}$ replace a deposit by ordinary notes of
exactly its claim, and marking a batch dead changes no claim. Resolution is the only step that moves claims without
moving tokens: it replaces the faces of the listed deposits by their payouts, which changes total claims by
$-\pi(\ps)\sum_o\delta_o$ in money and $u\sum_o\delta_o$ in goods. Per-asset conservation therefore holds along every
run exactly as long as each resolved list nets, $\sum_o \delta_o = 0$, and the three invariants above are what remains
true of a single deposit when it does not. We machine-check this on a ledger model with the seven actions shield,
deposit, post result, resolve, mark dead, settle, and refund (Result~\ref{res:settle}): on every run whose resolved
lists are distinct, collateralized, within each order's limit, and netted, the claims in every asset equal the vault
(\lean{settle\_refund\_conserves\_value}); a refund returns the deposit's own $(A, w)$ whatever its terms say, and a
deposit without its worst-case collateral cannot settle even when listed (\lean{cs1\_no\_refund\_or\_settle\_minting});
reservations by other holders in front of the owner's slot do not keep that slot from being admitted
(\lean{cs2\_squatter\_cannot\_block\_honest\_holder}); and after $T_{\mathrm{res}} + T_{\mathrm{post}}$ every unspent
deposit has an enabled exit (\lean{cs3\_no\_dead\_batch\_lockup}). The boundary is checked from both sides. When the
resolve step accepts any price and any list, $\mathsf{SETTLE}$ still reads the fill by a total rule---the whole
quantity strictly in the money, nothing strictly out of it, and at $L_o = \ps$ the opened value if it is at most $q_o$
and $0$ otherwise---so each step leaves a deposit untouched, refunds its own face, or settles it within its limit at
the published price with exact payouts (\lean{corrupt\_committee\_individual\_trader\_safe}), and every deposit still
has an exit after the deadline (\lean{corrupt\_committee\_exit\_always\_enabled}); conservation holds on such runs when
the lists net (\lean{netted\_corrupt\_run\_conserves\_value}), and a concrete run with one buyer, no seller, and a
price below the bid leaves claims in goods that the vault never received
(\lean{witness\_corrupt\_committee\_breaks\_conservation}).

\subsection{\texorpdfstring{Public price correctness via Legendre--Fenchel duality certificates}{Public price correctness via Legendre-Fenchel duality certificates}}\label{sec:semvm}

\para{Why convex conjugacy separates price correctness from committee privacy.} Let $f_o(p) = \max_{x \in \mathcal{A}_o}(u_o(x) - \langle p, x\rangle)$
be order $o$'s Legendre--Fenchel conjugate (indirect utility) and $g(p) = \langle p, S\rangle + \sum_o f_o(p)$ the batch
Lyapunov potential. For every price vector $p$ and every supply-conserving allocation $\sum_o x_o = S$,
\begin{equation}\label{eq:lyapunov}
\begin{aligned}
  \sum_o u_o(x_o) &= \sum_o \bigl(u_o(x_o) - \langle p, x_o\rangle\bigr) + \langle p, S\rangle \\
                  &\le \sum_o f_o(p) + \langle p, S\rangle = g(p),
\end{aligned}
\end{equation}
with equality if and only if every $x_o$ maximizes $u_o(x) - \langle p, x\rangle$ locally and $\sum_o x_o = S$ globally
(or $\sum_o x_o = S + \ys\mathbf{1}$ with $\langle p, \mathbf{1}\rangle = R_s$ in coupled books). Competitive
equilibrium is therefore an existential positive statement---no search trace or $T^K$ grid enters its verification!

\para{The certificate and its linear-time verifier.} For a book of $M$ orders over $K$ goods in the interval-basket
language, with valuations given as tiers of non-increasing limit price, a certificate consists of the prices $p$, the
fills $x_o$, one claimed conjugate value $\hat{f}_o$ per order, the venue's set flow $y$, and the unsold quantity
$d_k$ of each good. The verifier (\texttt{verify\_walrasian\_certificate}) checks three things. For each order,
$\hat{f}_o$ equals $f_o$ evaluated at the order's basket price, and $u_o(x_o) - \langle p, x_o\rangle = \hat{f}_o$:
since $u_o(x) - \langle p, x\rangle \le f_o(p)$ for every feasible $x$ (Fenchel--Young), the equality says that $x_o$
is a best response, without enumerating alternatives. For each good, $p_k \ge 0$, demand plus $d_k$ equals supply, and
$p_k d_k = 0$.
For the venue, $y$ is within its bound and no admissible change of $y$ is profitable at $\sum_k p_k$ against $R_s$. A
basket price is the difference of two prefix sums of $p$, and per-good demand is accumulated in a difference array.
Evaluating $f_o$ and $u_o$ takes one pass over the order's tiers, so for a book with $M_{\mathrm{tier}}$ tiers in total
the check costs $O(M_{\mathrm{tier}} + K)$ integer operations---$O(M + K)$ when the number of tiers per order is
bounded---independently of the grid size $T$. We machine-check that every
certificate satisfying these conditions is a Walrasian equilibrium of the book---individual optimality over all
feasible integer fills, venue optimality, clearing with complementary slackness, and equality in~\eqref{eq:lyapunov}
(\lean{walrasian\_certificate\_sound})---and that its allocation maximizes total welfare among all feasible integer
allocations within the same supply (\lean{walrasian\_welfare\_optimal}). No hypothesis of either theorem refers to
the party that produced the certificate, so a solver or committee that is corrupt in its entirety cannot have a
non-equilibrium accepted.

Equilibrium prices of a multi-good book are not unique, and because interval baskets are complements there is in
general no componentwise least price vector. In the prefix coordinates $\Phi_j = p_0 + \dots + p_{j-1}$ the equilibrium
prices are cut out by difference constraints $\Phi_u - \Phi_v \le c(u, v)$, one per residual arc of an equilibrium
allocation, so they form a lattice with a least element: the price vector whose every prefix sum is minimal, which for
$K = 1$ is the least clearing price of Section~\ref{sec:price}. The solver returns this vector with a witness of
constraints that hold with equality and reach every node from node $0$; checking the witness costs $O(K)$
(\texttt{verify\_least\_prefix\_witness}), and it is machine-checked that a certificate carrying such a witness has
every prefix sum at most that of any other certificate for the same book (\lean{least\_prefix\_witness\_sound}, by the
exchange property \lean{equilibrium\_exchange}: the prices of one equilibrium support the allocation of any other). The
verifier does not require the least-prefix vector: every equilibrium price vector passes, so the lexicographically
greatest one that the coupled protocol of Section~\ref{sec:coupled} opens is checked the same way, and the least-prefix
vector is the canonical choice of the solver.

Under a recursive zero-knowledge state-machine architecture (SemVM~\cite{arlynx2026atomic}, where a hiding state turn
proves in $\approx 32$\,ms into a $101$--$105$\kB{} proof verifying in $\approx 7$\,ms, amortizing to $344$\,B per call
across $720$ calls, and circuit upgrades are gated by kernel-checked $\mathsf{VaultSafe}$ / $\mathsf{VaultLive}$
conservation floors),~\eqref{eq:lyapunov} removes trust in the committee for \emph{price and fill correctness}:
\begin{itemize}
\item \emph{Validator-proved share books.} When the settlement ledger is a proved state cell whose batch turn verifies a
  collaborative or committed-polynomial hiding proof that every admitted slot's fill $x_o$ lies in its demand correspondence
  at $\ps$ (and $\Dg(\ps - 1) > S$ when $\ps > 0$ for least-price uniqueness) together with $\sum_o \delta_o = 0$, the
  $f$-threshold solvency failure of Section~\ref{sec:solvency} disappears: a $>f$ coalition can read orders early, but
  cannot certify an invalid clearing price or unbacked payout. For a single-good book, \texttt{audit\_cleared\_batch}
  specifies the exact batch-turn predicate: a posted $(\mathsf{RES}_b, M_b)$ is accepted if and only if the fills
  induced by $\mathsf{SETTLE}$ form the least-price equilibrium with zero external supply and zero disposal, which
  entails $\sum_o \delta_o = 0$.
\item \emph{Trader-proved local optimality and the voiding trade-off.} Alternatively, each trader (or an agent holding
  its order opening) can prove $x_o \in \arg\max_x(u_o(x) - \langle\ps, x\rangle)$ privately while the cell's
  $\mathsf{VaultSafe}$ floor checks $\sum_o \delta_o = 0$, requiring zero cryptographic proof over validator shares. If
  traders go offline and a corrupt trader withholds its local proof, however, voiding that slot changes aggregate excess
  demand---trading committee trust for an abort/griefing vector unless traders post slashable liveness bonds.
\end{itemize}

\section{Formal results}\label{sec:proved}

Table~\ref{tab:status} summarizes all seven formal results, separating theorems machine-checked in the Isabelle/HOL
session \isa{Function\_Release} (built on CryptHOL~\cite{basin2020crypthol}, 19 theories, no \texttt{sorry} and no added axiom) and in the Lean~4~\cite{demoura2021lean4} module
\texttt{PanZk.Bushel.UnimodularClearing} (no \texttt{sorry}, and no axiom beyond the three of Lean's standard library)
from paper proofs. Appendix~\ref{app:statements} gives the full mathematical statements with their Isabelle and Lean
names.

\begin{table}[t]
\caption{Status of formal results across Isabelle/CryptHOL, Lean~4, and paper proofs.}\label{tab:status}
\footnotesize\setlength{\tabcolsep}{3.5pt}
\begin{tabularx}{\columnwidth}{@{}r>{\RR}p{0.38\columnwidth}>{\RR}X@{}}
\toprule
 & Result & Verification status \\
\midrule
\ref{res:price} & Price, side-aware crossing volume, and price leakage & machine-checked (\isa{Function\_Release}, \isa{Function\_Release\_Clamp}) \\
\ref{res:privacy} & Single-good privacy against malicious adversaries & machine-checked for the protocol of Section~\ref{sec:clearing} with ideal preprocessing and channels, clamp and certificate included (\isa{malicious\_private}); reservation metadata on paper \\
\ref{res:correct} & Single-good correctness, robustness, and $\F_{8191^{13}}$ check & machine-checked for the same protocol (\isa{malicious\_correct}, \isa{malicious\_trades}); certificate soundness for uniform, pseudorandom and random-oracle weights machine-checked (\isa{cert\_uniform}, \isa{cert\_prg}, \isa{cert\_rom}) \\
\ref{res:built} & Implemented preprocessing, channel, adaptive \& QROM bounds & product check machine-checked (\isa{product\_check\_sound}, \isa{word\_exact}); composition, adaptive, and QROM proved on paper \\
\ref{res:coupled} & Coupled conversion books and transmission trees & proved on paper (Lemma~\ref{lem:tiling}, Theorem~\ref{thm:coupled}, Lemma~\ref{lem:link}) \\
\ref{res:cert} & Unimodular order language and equilibrium certificate & machine-checked in Lean~4 (Theorems~\ref{thm:tu} and~\ref{thm:cert}); existence of a certificate for every book on paper \\
\ref{res:settle} & Shielded settlement privacy and $f$-threshold conservation & ledger conservation, exits, and the $>f$ boundary machine-checked in Lean~4 (Theorem~\ref{thm:ledger}); privacy and share binding proved on paper (Lemma~\ref{lem:bind}, Theorem~\ref{thm:settle}) \\
\bottomrule
\end{tabularx}
\end{table}

\begin{res}[price, side-aware crossing, and price leakage]\label{res:price}
For any single-good book of integer-limit orders, $\ps$ in~\eqref{eq:price} is the unique least Walrasian equilibrium
price. Prioritizing marginal buyers in forward slot order ahead of marginal seller buy-backs in reverse slot order yields
an equilibrium allocation conserving total supply $S$ and executing $\min(\Bge(\ps),\Ale(\ps))$ real trades---the maximum
crossing volume achievable by any equilibrium allocation (\isa{side\_\allowbreak{}aware\_\allowbreak{}maximizes\_\allowbreak{}crossing\_\allowbreak{}trade}).
Whenever $\ps > 0$, some positive-quantity order has $L_o = \ps$; if a buyer is present and no bid exceeds any ask, $\ps$
equals the highest buyer limit; and two books with identical $(B, \ps)$ can have zero and positive traded volume.
\rpart{Assumes.} Single-good integer limits $L_o < N$ and non-negative integer quantities; zero-quantity orders are not
counted as active buyers or sellers.
\rpart{Does not cover.} Strategic bidding incentives or information leaked across repeated batches.
\end{res}

\begin{res}[single-good privacy]\label{res:privacy}
For every digit decomposition and $2^s$-way search width, the joint view of a static malicious adversary corrupting up
to $f$ of $n \ge 3f+1$ validators and any set of traders, together with honest traders' outputs, is simulated with
statistical distance $0$ from reservation metadata and submission times, $(B, R, \ps)$, and corrupt traders' own orders
and clamped fills $x_o$.
\rpart{Assumes.} Ideal preprocessing $\mathcal{F}_{\mathrm{prep}}$, ideal authenticated private reply channels, one
chain-decided string per slot before the first opening, and $2\max(B,1)Q + 1 \le P$ ($B \le 4{,}095$ for unit orders at
$P = 8191$).
\rpart{Does not cover.} Preventing a network adversary from delaying an honest trader past batch close (which marks its
slot unused in $R$ without exposing its order), slot-reservation identity on chain, or the 1-bit rationing boundary
inherent to slot priority.
\end{res}

\begin{res}[single-good correctness, robustness, and $\F_{8191^{13}}$ certificate]\label{res:correct}
Every syntactically valid masked order $\Delta_o$ places consistent degree-$f$ shares of a unique well-formed order
$o(\Delta_o)$, and every other string is rejected. Every decoded opening equals the true value regardless of up to $f$
wrong or late shares; the search outputs $\ps$; every trader decoding its pad recovers its exact side-aware clamped fill
$x_o$; and if $2f+1$ honest validators hold shares, the batch terminates once their shares arrive. Under faulty
preprocessing outside $\mathcal{F}_{\mathrm{prep}}$, any unit-order fill vector violating supply conservation or per-order
demand passes the 13-limb $\F_{8191^{13}}$ check with probability at most $(8191^{13}-1)^{-1} \approx 2^{-169}$ if the
weights are uniform in $\K^\times$. For the implemented weights $G(\sigma)$, expanded from the 22 opened coins, the bound is
$2^{-169} + \Adv^{\mathrm{prg}}_G$, $2^{-169} + q/8191^{22}$ ($\approx 2^{-169} + q\,2^{-286}$) after $q$ classical
random-oracle queries to $G$ before the coins open, and $2^{-169} + 2q_{\mathrm{q}}/8191^{11}$
($\approx 2^{-169} + q_{\mathrm{q}}\,2^{-142}$) against $q_{\mathrm{q}}$ quantum random-oracle queries.
\rpart{Assumes.} As in Result~\ref{res:privacy}; for the certificate, 22 uniform coins under degree-$f$ sharings that are
opened once the honest shares of all fills are fixed, and pseudorandomness of $G$ on that seed or the
random-oracle model.
\rpart{Does not cover.} Termination at $n = 3f+1$ if offline lateness excluded an honest validator (allowing an
all-or-nothing abort where honest parties output neither $\ps$ nor fills), or certifying leastness of $\ps$ and slot
priority under faulty preprocessing.
\end{res}

\begin{res}[implemented preprocessing, channel, adaptive corruption, and QROM]\label{res:built}
Replacing ideal preprocessing and channels with the implemented audited dealing, degree-$f$ folded extension-field
product check, encrypted dispute relays, and committed per-ticket ML-KEM-768 channels preserves
Results~\ref{res:privacy} and~\ref{res:correct} within statistical/computational distance $\eps_{\mathrm{prep}} + \eps_{\mathrm{ch}}$
(Appendix~\ref{app:built}), also against adversaries that are static during preprocessing and adaptively corrupt any
traders and up to $f$ total validators thereafter. If honest offline deliveries meet round deadlines, no honest
validator is blamed and at most $f(f+1)$ attempts fail. Against quantum random-oracle queries, the online clearing core
transfers without loss and the ML-KEM-768 channel reduces to K-PKE IND-CPA with square-root one-way-to-hiding loss.
\rpart{Assumes.} SHA3-256, SHAKE256, and Keccak-256 modeled as random oracles, IND-CCA of ML-KEM-768 (K-PKE IND-CPA for
the non-decapsulated QROM channel), EUF-CMA of ML-DSA-65, and heap erasures of attempt seeds, slot keys, and batch shares.
\rpart{Does not cover.} Adaptive corruption during preprocessing, OS stack/register/swap remnants outside the wiping
allocator, consensus safety, or QROM extraction for offline commit--reveal audit coins without larger $\theta$.
\end{res}

\begin{res}[coupled conversion books and transmission trees]\label{res:coupled}
For $K$ single-good books coupled by complete-set minting and merging at price $R_s < T$ with free disposal at price
$0$, a whole-unit equilibrium $(y, p)$ always exists, $\ys = \min\{y \in [-U, U] : \sum_i \mathrm{lo}_i(y) \le R_s\}$
and the lexicographically greatest price vector $p^\star$ at $\ys$ are unique, and the hidden-count scalar search
realizes $\mathcal{F}_{\mathrm{coupled}}$ (public $(B_1,\dots,B_K, R, p^\star, \ys)$ and private fills $x_o$) with
statistical distance $0$ under $\mathcal{F}_{\mathrm{prep}}$. On a tree of lossless links of public capacities $c_e$,
clamping each child staircase to $[-c_e, c_e]$ similarly outputs the unique least equilibrium node prices leak-free.
\rpart{Assumes.} Undecomposed $T$-level tables per slot, $2\max(2U+1, KT) + 1 \le P$, and the hypotheses of
Result~\ref{res:privacy}.
\rpart{Does not cover.} Hiding which book a slot belongs to, hiding $\ys$, or general $K$-good trader-level either-or
bids at high treewidth.
\end{res}

\begin{res}[unimodular order language and equilibrium certificate]\label{res:cert}
(a)~For every number of goods $K$, every choice of $m$ goods, and every $m$ baskets that are each a single good, a
contiguous interval of goods, or the complete set, the $m \times m$ matrix of basket indicators has determinant $-1$,
$0$ or $1$; the Ann/Bo matrix has determinant $2$. (b)~For every book of such orders, every external supply, and an
optional complete-set facility, a certificate that satisfies the verifier's conditions of Section~\ref{sec:semvm} is a
Walrasian equilibrium: every fill maximizes its order's utility net of payment over all feasible integer fills, the
set flow maximizes the venue's profit within its bound, every good clears with unsold units only at price zero, and
total welfare equals $\langle p, S\rangle + \sum_o f_o(p)$; moreover the certified allocation maximizes total welfare
among all feasible integer allocations whose demand for each good does not exceed the same supply. (c)~The prices of
one certificate support the allocation of any other certificate for the same book, and a certificate with a witness of
tight constraints reaching every prefix node from node $0$ has each prefix sum of its prices at most that of any other.
\rpart{Assumes.} Integer limits and quantities; valuations as lists of (limit, quantity) tiers, with (b) and (c)
stated for the acceptance predicate \lean{CertValid} of the Lean development.
\rpart{Does not cover.} Existence of a certificate for every book, which follows on paper from (a) by the
Unimodularity Theorem~\cite{baldwin2019understanding} and which the solver constructs; verified compilation of the Rust
verifier from \lean{CertValid}; which of several tied marginal orders is rationed; order languages outside interval
baskets; and privacy, since a certificate contains every fill and is checked either by a party that holds the opened
book or inside a hiding proof.
\end{res}

\begin{res}[shielded settlement]\label{res:settle}
Under the shielded settlement design of Sections~\ref{sec:joinsplit}--\ref{sec:solvency}, off-MPC $\mathsf{BIND}$
confirmations by $2f+1$ validators and on-chain $\mathsf{SETTLE}$ / note-read $\mathsf{REFUND}$ circuits over the
explicit live list $M_b$ realize $\mathcal{F}_{\mathrm{settle}}$ against up to $f$ corrupt validators, hiding order
side, quantity, limit, fill, and batch volume while preserving exact per-asset vault conservation. Against $>f$ corrupt
validators, every honest deposit still exits cleanly within its limit order at the certified $\ps$ or refunds in full,
while pool solvency in the market's two assets can fail by at most $BQ\,\pi(N-1)$ per batch unless price correctness is
proved via Section~\ref{sec:semvm}. On the ledger model of Section~\ref{sec:solvency}, the following are
machine-checked in Lean~4 (Theorem~\ref{thm:ledger}): per-asset conservation on every run whose resolved lists are
valid and netted; that a refund returns the deposit's own face and that an under-collateralized deposit cannot settle;
that reservations by other holders do not block the owner's slot; that every unspent deposit has an exit after the
posting deadline; and, when resolution accepts an arbitrary price and list, that each trader's settlement stays within
its own limit while conservation holds exactly when the lists net.
\rpart{Assumes.} Random-oracle hiding/binding of $\mathsf{note5Commit}$ and salted leaves, zero-knowledge and knowledge
soundness of JoinSplit, $\mathsf{BIND}$, and $\mathsf{SETTLE}$, finalized pool roots, and $2f+1$-signed bridge records.
The Lean model identifies a note by its position in the ledger and takes a confirmed slot to satisfy the
$\mathsf{BIND}$ admission predicate, so commitment collisions and proof soundness enter only through the paper proof.
\rpart{Does not cover.} Zero-knowledge circuit compilation for $\mathsf{BIND}$ and $\mathsf{SETTLE}$, on-chain bridge
signature verification, formal refinement from the Lean ledger model to the Rust implementation, or settlement-timing
metadata if wallets settle selectively.
\end{res}

\para{Model-to-code correspondence.} All single-good and coupled-book clearing protocols run in a standalone Rust crate
(\texttt{research/function-release-rs}); the equilibrium solver, the certificate verifier, and the settlement ledger
are a second crate (\texttt{pqois-clearing}). Neither is extracted from a proof assistant. Four explicit bindings and
boundaries link the Isabelle theories and the Lean module to the Rust code:
\begin{itemize}
\item \emph{Mechanized round program vs.\ Rust.} The CryptHOL clearing program (\isa{rclr}), which
  \isa{malicious\_private} and \isa{malicious\_correct} are about, has the rounds of the Rust clearing: the digit openings and the search, the
  side-splitting products, the four stages of the hidden block search at width $\lceil\sqrt{2B}\rceil$ on the length-$2B$
  residual sequence, the clipping products of~\eqref{eq:clip}, and in certified mode the coins, the optimality products,
  and one opening per limb of~\eqref{eq:cert}. It uses at most the numbers of comparison tables and triples that the Rust
  configuration provides (\isa{stock\_suffices}). Round-by-round correspondence with \texttt{clear.rs} and
  \texttt{turning.rs} is checked by inspection alongside the exported search-opening conformance suite
  (\isa{simout\_opens}, $54$ multi-digit batches) and the end-to-end clamped view-bijection tests below.
\item \emph{Exact view-coupling and brute-force reference tests.} On real audited preprocessing, signed round roots, and
  ML-KEM channels at $n = 4$, the test suite constructs explicit honest-dealer coin bijections verifying identical views
  across $4{,}096$ same-price unit and multi-unit book pairs ($284/512$ fail if raw excess demand is opened), $32$
  multi-unit sandwich books across $4$ $(\ps, \text{own fills})$ classes (\isa{view\_\allowbreak{}around\_\allowbreak{}a\_\allowbreak{}victim\_\allowbreak{}depends\_\allowbreak{}only\_\allowbreak{}on\_\allowbreak{}its\_\allowbreak{}own\_\allowbreak{}fills}),
  and $512$ coupled books across $14$ $(p^\star, \ys, \text{own fill})$ classes (\isa{coupled\_\allowbreak{}view\_\allowbreak{}depends\_\allowbreak{}only\_\allowbreak{}on\_\allowbreak{}the\_\allowbreak{}outputs}),
  plus $120$ multi-good batches checked against a brute-force equilibrium solver.
\item \emph{Unpacked model abstractions.} Reply unpacking in \isa{Function\_Release\_Malicious} models one field element
  per component rather than bit-packed answers, \isa{product\_check\_sound} takes the folding level equations
  symbolically rather than verifying the Rust loop directly, and \isa{cert\_rom} models the two-stage 512-bit SHAKE256
  expansion of the coins as one random oracle.
\item \emph{Lean predicates vs.\ the Rust verifier and ledger.} The Lean module defines its own acceptance predicate
  \lean{CertValid}, by indicator vectors, and its own ledger step relation. The Rust verifier computes with prefix
  sums and difference arrays, and the test suite compares it with a direct transcription of \lean{CertValid} on solver
  outputs and on single-field mutations of them, for acceptance and for rejection; the solver is compared with
  exhaustive search over allocations and prices on small random books, and its output is passed through the verifier
  before it is returned. The Rust ledger hashes commitments and nullifiers where the Lean model uses positions; its
  tests replay the three attacks of Section~\ref{sec:solvency} and evaluate the conservation predicate
  (\texttt{verify\_conservation\_invariant}) between steps, and the fill rule \texttt{compute\_total\_order\_fill}
  mirrors the Lean definition \lean{totalOrderFill}.
\end{itemize}

\section{Evaluation and related work}\label{sec:cost}

\begin{table}[t]
\caption{Measured kilobytes sent per validator per batch among $n = 100$ validators ($f = 33$, $1{,}000$ orders, one
fault-free run per column from \texttt{traffic.out} and \texttt{coupled.out}), for the construction of
Section~\ref{sec:clearing}: side-aware clamp on $2B$ residuals, and 13 certificate limbs in the certified mode.
Single-good columns use $256$ levels in 2-bit digits and 4-way search; coupled columns use $1{,}000$ unit orders across
$K = 3$ ($T = 64, R_s = 50$) or $K = 8$ ($T = 256, R_s = 200$) goods.}\label{tab:cost}
\centering\footnotesize\setlength{\tabcolsep}{2.4pt}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
 & 1-good & 1-good & 1-good & Coupled & Coupled \\
 & unit & cert. & block & $K=3$ & $K=8$ \\
 & (fan 2) & (fan 2) & (fan 2) & (fan 2) & (fan 1 / 2) \\
\midrule
Rounds & 23 & 25 & 24 & 65 & 97 / 65 \\
Comparisons & 101 & 101 & 101 & 981 & 3{,}241 / 4{,}735 \\
\midrule
Clearing & 29.9 & 33.2 & 46.0 & 43.2 & 129.8 / 181.8 \\
Prep.\ values & 420.4 & 432.1 & 2{,}058.8 & 1{,}991.2 & 6{,}650.8 / 9{,}086.6 \\
Roots+paths & 190.3 & 197.0 & 210.6 & 339.2 & 450.9 / 349.4 \\
\textbf{Total (kB)} & \textbf{640.6} & \textbf{662.3} & \textbf{2{,}315.4} & \textbf{2{,}373.6} & \textbf{7{,}231.5 / 9{,}617.8} \\
\midrule
In votes & 486.3 & 501.3 & 2{,}141.0 & 2{,}071.8 & 6{,}819.1 / 9{,}305.9 \\
\bottomrule
\end{tabular}
\end{table}

\para{Measured traffic.} Table~\ref{tab:cost} reports validator-to-validator traffic at $n = 100$
and $B = 1{,}000$ orders (complete 16-row sweep in Appendix~\ref{app:costs}). The clamp works on $2B = 2{,}000$ residuals in
$45$ blocks of $45$ places, which takes $89$ hidden comparisons and $6{,}935$ products besides those inside the comparisons, the
$1{,}000$ side-splitting products included. Against an earlier version that opened un-clamped residuals to the traders
($409.9$\kB{}), it adds about $230$\,B per unit order ($640.6$\kB{}); against the earlier certified mode,
which spent one comparison table per order ($1{,}762.9$\kB{}), it \emph{reduces} traffic by a factor of $2.7$ to
$662.3$\kB{} ($501.3$\kB{} if round roots ride inside consensus votes). Multi-unit blocks ($q_o \le 255$, 19-bit field) cost
$2{,}315.4$\kB{}, because each of their 2-digit comparison tables holds $1{,}536$ entries. Coupled conversion clearing across
$K = 8$ goods and $256$ levels sends $7.23$\MB{} in $97$ rounds (bisection) or $9.62$\MB{} in $65$ rounds (4-way search),
scaling as $O(K\sqrt{T}\log U)$ independently of order count beyond per-book clamps. Each validator also receives
$1.31$\MB{} of trader ML-KEM ciphertexts and sends $453$\kB{} of private replies.

\para{Size of an order.} The masked order $\Delta_o$ is $94$\,B with its $92$\,B slot header. It is not the whole of what an
order puts on chain: the signed cell that carries it is $780$\,B, the reservation made before it is $142$\,B, and the
order's share of the block's receipt with $51$ signatures is $279$\,B when $1{,}000$ reservations share a block, so an
order occupies $1{,}201$\,B, and a batch of $1{,}000$ occupies $1.20$\MB{}. Off chain, the trader sends the validators
$131.2$\kB{} of ML-KEM ciphertexts with their Merkle paths and receives $45.3$\kB{} of replies.

\para{Tests.} Across $68$ library tests, a probing-allocator heap-erasure test, and $68$ systematic fault mutations (\texttt{scripts/mutate.py}),
$62$ mutations are killed by named tests and the remaining $6$ (two redundant coupled range guards and four single-process
display/board invariants) are documented with zero unexpected survivors.

\para{Solving and verifying a certificate.} For a book of $M = 4{,}000$ two-tier buy and sell orders over $K = 32$
goods with single-good, interval, and complete-set baskets and a complete-set facility, the solver computes the
least-prefix equilibrium in $48$--$52$\,ms, and the certificate together with its least-prefix witness verifies in
$90$--$98$\,\textmu s (release build, single Apple Silicon core, range across repeated runs). At two tiers per order, verification costs $O(M + K)$ integer operations; it does not depend
on the number of price levels, whereas the coupled clearing protocol that reaches an equilibrium under shares sends
megabytes per validator (Table~\ref{tab:cost}). The unimodularity checker of the same crate evaluates exact fraction-free determinants and
confirms the proved bound on all $210$ bases formed from the $10$ interval baskets over $K = 4$ goods, while
reporting determinant $\pm 2$ and one unreachable supply point for the Ann/Bo pair.

\para{Related work.} Frequent batch auctions~\cite{budish2013hft} eliminate continuous-time sniping by publishing
aggregate curves that disclose the resting book. Product-mix auctions and unimodular demand theory---developed by
Klemperer~\cite{klemperer2018product}, Baldwin and Klemperer~\cite{baldwin2019understanding}, Tran and
Yu~\cite{tran2017tropical}, Baldwin et al.~\cite{baldwin2023solving}, Murota~\cite{murota2022dca}, and Fujishige and
Yang's universal dynamic auction for all unimodular demand types~\cite{fujishige2025universal}---establish when sealed
concave bids admit integral Walrasian equilibria, without cryptographic privacy; total unimodularity of interval and
network matrices is classical~\cite{schrijver1986theory}; mechanizing it in Lean~4 places the order-language boundary
and the equilibrium certificate in one kernel-checked development. In MPC auctions, Bogetoft et
al.~\cite{bogetoft2008live} introduced binary search with public comparison signs across three passive servers that
opened every bidder's marginal quantity at $\ps$. Jutla~\cite{jutla2015upending} proposed periodic MPC double auctions
revealing price and matched volume while noting that rationing fractions leak informed flow. Cartlidge, Smart and Talibi
Alaoui~\cite{cartlidge2018mpc} emulated continuous, periodic volume-maximizing, and dark-pool mechanisms under 2-/3-party
MPC (opening matched quantities to servers), and Mazloom, Diamond, Polychroniadou and Balch~\cite{mazloom2023priority}
built data-independent MPC priority queues achieving polylogarithmic continuous double-auction updates per order rather
than uniform-price batch clearing. Chiang et al.~\cite{chiang2023correlated} output only a clearing price and private
fills, but sample a noisy differentially private price requiring an external liquidity provider to absorb imbalance.
COMMON~\cite{garreta2023common} decrypts aggregated per-level amounts, Polychroniadou et
al.~\cite{polychroniadou2025indifferential} reveal volume once matched, our earlier histogram
preprint~\cite{arlynx2026dark} published aggregates without marginal rationing, and Arote, Saiz and Kiffer's survey of
$22$ private matching families~\cite{arote2026sok} finds none publishing an exact uniform clearing price alone without
matched volume. Standard MPC primitives underlie our masked inputs~\cite{cartlidge2018mpc,lu2019honeybadger}, rotated
one-hot lookup tables~\cite{bruggemann2023flute}, cyclic range comparisons~\cite{makri2021rabbit}, folded product
checks~\cite{damgard2007scalable,goyal2020malicious}, and certificate validation~\cite{dehoogh2015certificate}. New
here, to our knowledge, are: (i)~exact uniform-price double-auction clearing that hides traded volume and trade
existence via side-aware inside-MPC $O(\sqrt{B})$ block-search fill clamping and pre-masked complete-order slots;
(ii)~characterizing exact-price leakage; and (iii)~leak-free multi-good clearing of unimodular conversion-coupled and
tree-linked markets via hidden counterfactual base-price counting.

\section{Limitations, reproducibility, and disclosure}\label{sec:limits}

\para{Limitations.} (1)~\emph{Threshold $f+1$.} Any $f+1$ colluding validators ($34$ of $100$) can reconstruct every
submitted order silently before batch close, alter openings if $f$ honest shares are delayed, and break pool solvency in
the market's two assets unless paired with Section~\ref{sec:semvm}'s duality proofs. (2)~\emph{Rationing and repeated
batches.} Deterministic slot priority leaves a 1-bit boundary residue to a trailing marginal trader, and repeated
batches let an active trader probe resting limits (and cross-book staircases through $\ys$ in coupled markets).
(3)~\emph{Exclusion and offline deadlines.} Delaying an honest trader past batch close omits its slot ($o \in R$), which
can thin a batch, and excluding an honest validator during synchronous offline preprocessing at $n = 3f+1$ degrades
online liveness to abort-with-no-output. (4)~\emph{Prototype scope.} The MPC prototype runs all clearing parties in a
single process over typed channels. The settlement ledger, the $\mathsf{BIND}$, $\mathsf{SETTLE}$ and
$\mathsf{REFUND}$ relations, the equilibrium solver, and the certificate verifier execute over opened values with their
ledger and certificate invariants machine-checked in Lean~4; compiling those relations into zero-knowledge circuits,
the bridge verifier and recursive equilibrium books of Section~\ref{sec:semvm}, and the interval-basket, tree-linked
and two-good either-or MPC extensions of Table~\ref{tab:markets} remain future implementation work.

\para{Acknowledgments.} We thank the anonymous Hexagon referee for detailed and constructive feedback on an earlier
version of this paper.

\para{Reproducibility and disclosure.} The companion archive includes all 19 Isabelle theories of session
\isa{Function\_Release}, the paper proof manuscript, the Rust crate with its 68 unit tests, erasure harness, 68-entry
mutation runner, browser demonstration, and saved benchmark outputs (\texttt{traffic.out}, \texttt{coupled.out}, \texttt{goods-tests.out},
\texttt{clamp-mutations.out}), together with the crate \texttt{pqois-clearing} (solver, certificate verifier, and
settlement ledger with their tests) and the Lean~4 module \texttt{PanZk.Bushel.UnimodularClearing}. Under the IACR Policy on the Use of Artificial Intelligence Tools, this article is designated
\textbf{Predominantly AI-generated work}: AI systems (Anthropic Claude, Google Gemini, and OpenAI Codex) performed the
bulk of the technical derivations, mechanized Isabelle/CryptHOL theories and Lean~4 proofs, Rust implementations, internal security
audits, and manuscript drafting under Ember Arlynx's problem formulation, architectural direction, and critique. Ember
Arlynx takes full responsibility for the work's content and integrity. The accompanying software is an unaudited
research prototype.

{\footnotesize
\bibliographystyle{abbrvunsrt}
\bibliography{refs}
}

\appendix
\section{Full statements}\label{app:statements}

Notation follows the body. Let $C$ be the set of corrupt validators ($|C| \le f$), $H$ the honest validators
($|H| \ge 2f+1$, $n \ge 3f+1$), and $B$ the number of live (accepted) orders in slot order after removing the public set
$R$ of unused or syntactically malformed slots. Set $Q = 1$ for unit orders ($b = 0$) and $Q = 2^b - 1$ for multi-unit
blocks, and let $\beta = \max(B,1)\,Q$. The field conditions are $n < P$, $2^{w_j} \le P$ for every digit width $w_j$,
$2^b \le P$, and $2\beta + 1 \le P$ ($2\max(2U+1, KT) + 1 \le P$ for coupled books of $K$ goods and $T$ levels with
batch unit bound $U \le BQ$). The implementation uses $P = 2^{13}-1 = 8191$ for unit orders and $P = 2^{19}-1 = 524287$
for multi-unit blocks ($b = 8$).

\subsection{Ideal functionalities}\label{app:ideal}

\para{Single-good functionality $\mathcal{F}_{\mathrm{price}}$.}
\begin{enumerate}
\item \emph{Reservations.} When a trader reserves a slot up to the field cap $B_{\max}$ ($2\max(B_{\max},1)Q + 1 \le P$),
  the adversary learns the slot index, one-time holder key, funding reference, ciphertext root, and the time at which a
  masked string is posted.
\item \emph{Inputs.} Each honest trader submits a well-formed order $(L_o, q_o, \varsigma_o)$. For each corrupt slot the
  simulator submits a well-formed order or $\bot$, and may mark honest slots unused without learning their orders (under
  timely channel delivery no honest slot is marked unused).
\item \emph{Outputs.} Let $R$ be the unused slots and let the remaining $B$ orders form the batch. Every party receives
  $(B, R, \ps)$ from~\eqref{eq:price}, and each live trader $o$ receives its exact post-clearing clamped holding $x_o$
  from~\eqref{eq:side-turns}--\eqref{eq:telescope} in both uncertified and certified modes.
\end{enumerate}
\emph{With abort.} If offline lateness left fewer than $2f+1$ honest validators holding stock shares, the adversary first
receives $(B, R, \ps)$ and corrupt traders' fills $x_o$ and chooses \emph{continue} or \emph{abort}; on \emph{abort},
every honest party outputs only that the batch aborted (neither $\ps$ nor any fill), because a round counts as decoded
only when all its openings decode.

\para{Coupled functionality $\mathcal{F}_{\mathrm{coupled}}$.} Identical to $\mathcal{F}_{\mathrm{price}}$, except each
reserved slot publicly names a book $i \in \{0,\dots,K-1\}$ in a market with complete-set conversion price $R_s < T$ and
free disposal at price $0$. Every party receives $(B_0,\dots,B_{K-1}, R, p_0^\star,\dots,p_{K-1}^\star, \ys)$, where
$\ys$ is the least minted set count admitting an equilibrium and $p^\star$ is the lexicographically greatest equilibrium
price vector at $\ys$, and each live trader receives its side-aware clamped fill $x_o$ in book $i(o)$ at supply
$S_{i(o)} + \ys$.

\para{Shielded settlement functionality $\mathcal{F}_{\mathrm{settle}}$.} Extends $\mathcal{F}_{\mathrm{price}}$ with an
ideal multi-asset shielded pool over money asset $a_M$ (price schedule $\pi(h)$) and goods asset $a_G$ (lot size $u$).
Funding debits worst-case collateral $w(L_o, q_o, \varsigma_o)$ in asset $A(\varsigma_o)$ and emits an opaque deposit
handle $d$ and timestamp. Only the first confirmed slot naming $d$ whose holder matches $d$'s committed $\eta_o$ becomes
live. After clearing, settling live slot $o$ credits fresh shielded notes for $(1-\varsigma_o)\pi(L_o)q_o - \pi(\ps)\delta_o$
money and $\varsigma_o u q_o + u\delta_o$ goods ($\delta_o = x_o - \varsigma_o q_o$) to committed owner $\omega_o$, while
any blank slot, unattached deposit, or aborted batch refunds the deposit's exact $(A, w)$.

\subsection{Price, side-aware crossing, and telescoped block-search clamp}\label{app:price}

Let $\Dge(p) = \sum_o q_o\ind{L_o \ge p}$ and $U(p) = \Dge(p) - \Dg(p)$. Fills $x_o$ \emph{are in demand} at $p$ if
$x_o = q_o$ for $L_o > p$, $0 \le x_o \le q_o$ for $L_o = p$, and $x_o = 0$ for $L_o < p$. Define real buyer acquisitions
$\mathrm{bought}(x) = \sum_{o:\varsigma_o=0} x_o$ and real seller sales
$\mathrm{sold}(x) = \sum_{o:\varsigma_o=1}(q_o - x_o)$.

\begin{thm}[price and side-aware crossing volume]\label{thm:price}
For any single-good book:
(a)~Fills in demand at $p$ with $\sum_o x_o = S$ exist if and only if $\Dg(p) \le S \le \Dge(p)$, and $\ps$
in~\eqref{eq:price} is the least such price.
(b)~At any equilibrium price $p$, every equilibrium allocation $y$ satisfies
$\mathrm{sold}(y) = \mathrm{bought}(y) \le \min(\Bge(p), \Ale(p))$, and the side-aware allocation $x$
of~\eqref{eq:side-turns} satisfies $x_o$ in demand, $\sum_o x_o = S$, and
$\mathrm{bought}(x) = \mathrm{sold}(x) = \min(\Bge(p), \Ale(p))$.
(c)~If $\ps > 0$ then $U(\ps) > 0$ and $\Dg(\ps - 1) > S \ge \Dg(\ps)$.
(d)~Counting only orders with $q_o > 0$, if no buyer's limit exceeds any seller's, $\ps$ is the highest buyer limit (or
$0$ with no buyer), and if all bids lie strictly below all asks then $\mathrm{bought}(x) = 0$.
(e)~There exist books with identical $(B, \ps)$ of which one executes $0$ trades and the other executes $1$.
\end{thm}
\begin{proof}
(a), (c)--(e) are machine-checked in \isa{Function\_Release} (\isa{equilibrium\_iff\_interval},
\isa{price\_least\_equilibrium}, \isa{order\_at\_price}, \isa{price\_is\_highest\_bid}, \isa{no\_trade\_when\_separated},
\isa{no\_trade\_example}). For (b), machine-checked as \isa{side\_\allowbreak{}aware\_\allowbreak{}maximizes\_\allowbreak{}crossing\_\allowbreak{}trade}
in \isa{Function\_Release\_Clamp}, splitting $\sum_o y_o = S = \sum_{o:\varsigma_o=1} q_o$ into buyers and sellers gives
$\mathrm{bought}(y) = \mathrm{sold}(y)$; demand bounds give $\mathrm{bought}(y) \le \Bge(p)$ and
$\mathrm{sold}(y) \le \Ale(p)$. Under~\eqref{eq:side-turns}, $\lft = S - \Dg(p) = \Ale(p) - \Bg(p)$ with
$\Bg(p) \le \Ale(p)$, so marginal buyers acquire $\min(\lft, \Beq(p))$ units and total buyer volume is
$\Bg(p) + \min(\Ale(p) - \Bg(p), \Beq(p)) = \min(\Bge(p), \Ale(p))$, while marginal seller buy-backs retain
$\min(\lft - \Beq(p), \Aeq(p))$, summing with strict demand to $\Dg(p) + \min(\lft, \Beq(p) + \Aeq(p)) = S$.
\end{proof}

\begin{lem}[telescoped clamp]\label{lem:telescope}
For any price $p$, starting residual $\mathit{left} \ge 0$, and non-increasing prefix residuals
$R_k = \mathit{left} - \sum_{i < k} w_i$ with $w_i \ge 0$ and $M_k = \max(R_k, 0)$, each step allocation
$\min(\max(R_k, 0), w_k)$ equals $M_k - M_{k+1}$. At any single-good equilibrium price $p$ with
$\mathit{left} = S - \Dg(p)$ and $\sum_{i < m} w_i = U(p)$, $M_m = \max(\mathit{left} - U(p), 0) = 0$.
\end{lem}
\begin{proof}
Machine-checked as \isa{fills\_telescoped} and \isa{nothing\_left\_at\_equilibrium}, and for the $2B$ takings
of~\eqref{eq:side-turns} as \isa{side\_fill\_telescoped} and \isa{resid\_end}: if $w_k = 0$ then $R_{k+1} = R_k$
and $M_k - M_{k+1} = 0$; otherwise $R_{k+1} = R_k - w_k$, and checking $R_k \le 0$, $0 < R_k \le w_k$, and $R_k > w_k$
gives $\min(\max(R_k, 0), w_k)$ in all three cases. At equilibrium $S \le \Dge(p) = \Dg(p) + U(p)$, so
$\mathit{left} - U(p) \le 0$.
\end{proof}

\begin{lem}[hidden block search of a falling sequence]\label{lem:falling}
Let $R_0 \ge R_1 \ge \dots \ge R_{m-1}$ be non-increasing integers and $s > 0$ a block width with
$c = \lceil m/s\rceil$. Set $u_j = \ind{j < c \wedge R_{js} > 0}$, $e_j = u_j - u_{j+1}$,
$P_k = e_{\lfloor k/s\rfloor} R_k$, $\bar{R}_q = \sum_{j:\,js+q < m} P_{js+q}$, and $v_q = \ind{\bar{R}_q > 0}$. Then:
(a)~for every $k < m$,~\eqref{eq:clip} equals $\max(R_k, 0)$; and
(b)~$s\sum_{j < c} u_{j+1} + \sum_{j < c} e_j + \sum_{1 \le q < s} v_q = |\{k < m : R_k > 0\}|$.
\end{lem}
\begin{proof}
Part~(a) is machine-checked as \isa{clip} in locale \isa{falling} of \isa{Function\_Release\_Clamp} (instantiated by
\isa{ex\_falling\_clip}): monotonicity of $R$ makes $u_0 \ge \dots \ge u_c = 0$ a binary step, so $e_j \in \{0,1\}$ is
$1$ for at most one turning block $J$. Blocks $j < J$ have $u_{j+1} = 1, e_j = 0$, and $R_k \ge R_{(j+1)s} > 0$, giving
$R_k$; blocks $j > J$ (or all blocks when $u_0 = 0$) have $u_{j+1} = e_j = 0$ and $R_k \le R_{js} \le 0$, giving $0$;
on block $J$, $u_{J+1} = 0$, $P_k = R_k$, and $\bar{R}_q = R_{Js+q}$, so $q = 0$ gives $R_{Js} > 0$ and $q > 0$ gives
$\ind{R_k > 0} R_k = \max(R_k, 0)$. For~(b), blocks $j < J$ contain $s\sum_{j<c} u_{j+1}$ positive entries, block $J$
head contributes $\sum_j e_j = 1$ (or $0$ if $u_0 = 0$), and offsets $1 \le q < s$ inside block $J$ contribute
$\sum_{q=1}^{s-1} v_q$.
\end{proof}

\subsection{Single-good privacy and correctness}\label{app:privacy}

\begin{lem}[Shamir shift]\label{lem:shift}
For $|C| \le f$ and $h_C(X) = \prod_{c \in C}(1 - X/\alpha_c)$, the map $F \mapsto F + \delta h_C$ is a degree-$\le f$
polynomial bijection shifting $F(0)$ by $\delta$ while preserving all shares on $C$; for $|C| = f$, $F(0)$ and
$(F(\alpha_c))_{c \in C}$ uniquely determine $F$.
\end{lem}

\begin{lem}[masked orders]\label{lem:string}
For every correctly shared slot, $\Delta_o \mapsto o(\Delta_o)$ is a bijection between valid-length bitstrings and
well-formed orders; rotated tables and flipped bits retain degree $\le f$; and for any fixed order, $\Delta_o$ is
uniform and independent of the shares on $C$.
\end{lem}

\begin{lem}[cyclic range comparison]\label{lem:cmp}
For $|v| \le \beta$ with $1 \le \beta$, $2\beta + 1 \le P$, and uniform $r \in \F_P$, $v > 0$ holds iff
$r \in [c - \beta, c - 1] \bmod P$ where $c = v + r \bmod P$, and $(r, a_1, b_1, a_2, b_2) \mapsto (c, d_1, e_1, d_2, e_2)$
is an invertible triangular bijection.
\end{lem}

\begin{lem}[triangular masked transcript]\label{lem:masked}
Suppose every opened value is a public linear combination (with coefficients determined by earlier openings) of
degree-$\le f$ sharings whose free rows are independent and uniform given their secrets and whose derived rows are fixed
public affine forms of free rows. If every opening in protocol order is either \emph{masked} as $\eta_i \zeta_i + \phi_i$
($\eta_i \ne 0$ public, $\zeta_i$ a fresh uniform secret used nowhere else, $\phi_i$ a function of inputs and earlier
designated secrets) or \emph{determined} by the ideal outputs, adversary data, and earlier openings, then all masked
openings are jointly uniform and independent of the inputs, and any two inputs sharing the same ideal outputs admit a
coin bijection preserving all shares on $C$ and every published share.
\end{lem}

\begin{thm}[single-good privacy]\label{thm:privacy}
Under $\mathcal{F}_{\mathrm{prep}}$, ideal private channels, $n \ge 3f+1$, and the field conditions, the single-good
protocol of Section~\ref{sec:clearing} realizes $\mathcal{F}_{\mathrm{price}}$ (with abort when $|H'| < 2f+1$) with
statistical distance $0$ against any static malicious adversary corrupting at most $f$ validators and any traders, in
both modes and for all digit and search widths.
\end{thm}
\begin{proof}
Machine-checked as \isa{malicious\_private}: the adversary's view together with the honest traders' outputs has the same
distribution in the real execution, whose clearing is the round program with side-aware clamping and the certificate,
and in the ideal one, where the honest orders go to the functionality only. The one part outside the theorem is the
public reservation metadata, which is independent of all orders and which the simulator receives. The argument is that
of Lemma~\ref{lem:masked}, one round at a time (\isa{clear\_sim}, \isa{clamp\_sim}). Beyond the price search, every
opening---the Beaver differences of $\sh{\mathit{at}_o}\cdot\sh{\varsigma_o}$,
the masked excesses and lookup differences of the unopened block-head and intra-block comparisons, the Beaver
differences of $\sh{e_j}\cdot\sh{R_k}$, $\sh{u_{j+1}}\cdot\sh{R_k}$, $\sh{v_q}\cdot\sh{P_k}$, and optimality products
$\sh{d_o}$, and the 22 beacon coin sharings---consumes a fresh one-use comparison table, triple, or coin sharing from
$\mathcal{F}_{\mathrm{prep}}$ (Table~\ref{tab:openings}), while the 13 certificate limbs equal $0^{13}$ and $z_o$ is
masked by $\rho_o$ for honest slots or equals $x_o + \rho_o$ for corrupt slots; the hidden comparisons are within range
because every residual satisfies $|R_k| \le \beta$, and so does every place sum $\bar{R}_q$, which is $0$ or a residual
of the turning block. Unique degree-$f$ decoding makes the honest validators' values the true ones in both executions.
\end{proof}

\begin{thm}[single-good correctness, robustness, and $\F_{8191^{13}}$ certificate]\label{thm:correct}
Under the hypotheses of Theorem~\ref{thm:privacy}: (a)~a slot is live iff its string is well formed, encoding a unique
order $o(\Delta_o)$; (b)~every decoded opening equals the true secret regardless of up to $f$ wrong or delayed shares;
(c)~the search outputs $\ps$; (d)~every trader decoding its pad obtains its exact side-aware clamped holding $x_o$
of~\eqref{eq:side-turns}--\eqref{eq:telescope}, conserving $S$ and maximizing crossing volume, and in certified mode all
13 limbs of~\eqref{eq:cert} open to $0$; (e)~if $|H'| \ge 2f+1$ honest validators hold shares, the batch terminates once
their posts arrive; (f)~under faulty preprocessing outside $\mathcal{F}_{\mathrm{prep}}$, let a possibly randomized
adversary fix the $B + 1$ conservation and unit-demand terms of~\eqref{eq:cert} in $\F_P$, not all $0$, before the coins
$\sigma$ are opened, let $\sigma$ be uniform in $\F_P^{\theta_{\mathrm{c}}}$, and write $\K = \F_{P^d}$. The probability that all $d$ limbs
of~\eqref{eq:cert} open to $0$ is at most
\begin{align*}
  &\tfrac{1}{P^d - 1} && \text{uniform $\gamma \in (\K^\times)^{B+1}$,}\\
  &\tfrac{1}{P^d - 1} + \Adv^{\mathrm{prg}}_G(\mathcal{D}) && \text{$\gamma = G(\sigma)$, standard model,}\\
  &\tfrac{1}{P^d - 1} + \tfrac{q}{P^{\theta_{\mathrm{c}}}} && \text{$\gamma = G(\sigma)$, $q$ classical RO queries,}\\
  &\tfrac{1}{P^d - 1} + \tfrac{2q_{\mathrm{q}}}{P^{\theta_{\mathrm{c}}/2}} && \text{$\gamma = G(\sigma)$, $q_{\mathrm{q}}$ quantum RO queries,}
\end{align*}
where $\mathcal{D}$, given weights, runs the adversary once and tests whether~\eqref{eq:cert} vanishes, and $q$ (respectively $q_{\mathrm{q}}$) bounds the
adversary's oracle queries before $\sigma$ opens. At $P = 8191$, $d = 13$, $\theta_{\mathrm{c}} = 22$ the terms are
$(8191^{13}-1)^{-1} \approx 2^{-169}$, $q/8191^{22} \approx q\,2^{-286}$, and $2q_{\mathrm{q}}/8191^{11} \approx q_{\mathrm{q}}\,2^{-142}$. Conversely, if all terms are $0$, the fills are an
allocation in demand at $\ps$ with $\sum_o x_o = S$.
\end{thm}
\begin{proof}
For parts~(a)--(e), \isa{malicious\_correct} and \isa{malicious\_trades} are machine-checked: no run ends in an error, a run
that ends outputs the price of a book in which every live honest order stands as its owner gave it together with the
side-aware fills, and it ends if $2f+1$ honest posts are present in each round. They rest on unique degree-$f$
agreement on $\ge f+1$ honest points (\isa{decoded\_right}), the search (\isa{coded\_search\_finds\_price}), and
Theorem~\ref{thm:price}(b) with Lemmas~\ref{lem:telescope}--\ref{lem:falling} (\isa{side\_fill\_telescoped}).

Part~(f) is machine-checked in the theory \isa{Function\_\allowbreak{}Release\_\allowbreak{}Certificate}. \emph{Uniform weights} (\isa{cert\_uniform}): let
$e_i$ be a nonzero term. For any values of the other weights there is at most one $\gamma_i \in \K^\times$ for which the
sum is $0$, and $\gamma_i$ is uniform on $P^d - 1$ values. \emph{Pseudorandom weights} (\isa{cert\_prg}): the terms are
drawn independently of $\sigma$, so the game with weights $W$ is $\mathcal{D}(W)$, and exchanging $G(\sigma)$ for uniform
weights changes its probability by at most $\Adv^{\mathrm{prg}}_G(\mathcal{D})$. \emph{Random oracle} (\isa{cert\_rom}): the
adversary has asked for at most $q$ points when it fixes the terms, and the uniform $\sigma$ is one of them with
probability at most $q/P^\theta$; otherwise $G(\sigma)$ is uniform and independent of the terms, and the first bound
applies. The limbs are the coordinates of the sum in a basis of $\K$ over $\F_P$, so all of them being $0$ makes the sum
$0$ (\isa{limbs\_sum}, \isa{acc\_terms}). The converse is \isa{cert\_meaning}: a zero product $d_o$ makes $x_o - \mathit{strict}_o$ either $0$ or
$\mathit{at}_o$, and the zero conservation term is an equation of integers because $B < P$. For quantum random-oracle
queries (on paper): let $|\psi_t\rangle$ ($t = 1,\dots,q_{\mathrm{q}}$) be the pre-opening oracle input states under $G$;
reprogramming $G$ at $\sigma$ to fresh uniform weights $W \in (\K^\times)^{B+1}$ changes the $t$-th oracle output in
$\ell_2$-norm by at most $2\|\Pi_\sigma|\psi_t\rangle\|_2$, so by unitarity and Cauchy--Schwarz over uniform
$\sigma \in \F_P^{\theta_{\mathrm{c}}}$ independent of $G$, the acceptance probability shifts by at most
$2\sum_{t=1}^{q_{\mathrm{q}}}\mathbb{E}_\sigma[\|\Pi_\sigma|\psi_t\rangle\|_2] \le 2q_{\mathrm{q}}P^{-\theta_{\mathrm{c}}/2}$~\cite{ambainis2018o2h}.
In the implementation $G$ keys SHAKE256 through a 512-bit intermediate seed; treating the two sponge calls as separate
random oracles adds at most $q/2^{512}$ classically and $2q_{\mathrm{q}}/2^{256}$ quantumly. The coins open in
the round of the Beaver differences of $\sh{d_o}$, and those openings are determined by the honest shares that exist
before the round.
\end{proof}

\subsection{Coupled conversion books and transmission-link clamping}\label{app:coupled}

\begin{lem}[coupled tiling with free disposal]\label{lem:tiling}
In a $K$-good conversion market with complete-set price $R_s < T$, batch unit bound $U \le BQ$, and free disposal at
price $0$, let $\mathrm{lo}_i(y) = \min\{p < T : D_{i,>}(p) \le S_i + y\}$ ($T$ if $S_i + y < 0$) and
$\Phi(y) = \sum_{i=0}^{K-1}\mathrm{lo}_i(y)$. Then:
(a)~book $i$ clears at price $p_i$ under $y$ minted sets iff $\mathrm{lo}_i(y) \le p_i \le \mathrm{lo}_i(y-1)$;
(b)~$\Phi$ is non-increasing, $\ys = \min\{y : \Phi(y) \le R_s\}$ lies in $[-U, U]$, the equilibrium price set at $\ys$
is the non-empty slice $\prod_i[\mathrm{lo}_i(\ys), \mathrm{lo}_i(\ys-1)] \cap \{\sum_i p_i = R_s\}$, and its
lexicographic maximum is $p_i^\star = \mathrm{lo}_i(\ys) + M_i - M_{i+1}$ where
$M_i = \max(R_s - \Phi(\ys) - \sum_{i'<i}(\mathrm{lo}_{i'}(\ys-1) - \mathrm{lo}_{i'}(\ys)), 0)$ and $M_K = 0$;
(c)~for $S_i + y \ge 0$, $\mathrm{lo}_i(y) = |\{m < T : E_i(m) - y > 0\}|$ over the non-increasing sequence $E_i(m) - y$.
\end{lem}
\begin{proof}
(a)~$D_{i,>}(p_i) \le S_i + y \iff p_i \ge \mathrm{lo}_i(y)$, while for $p_i > 0$,
$S_i + y \le D_{i,\ge}(p_i) = D_{i,>}(p_i - 1) \iff p_i - 1 < \mathrm{lo}_i(y - 1) \iff p_i \le \mathrm{lo}_i(y - 1)$;
at $p_i = 0$ free disposal drops the upper demand bound and $\mathrm{lo}_i(y) = 0 \le 0 \le \mathrm{lo}_i(y-1)$ still
holds. If $S_i + y < 0$ then $\mathrm{lo}_i(y) = T > \mathrm{lo}_i(y-1)$ or no price $< T$ lies in the interval.
(b)~At $y = U$, $D_{i,>}(0) \le U \le S_i + U$ gives $\Phi(U) = 0 \le R_s$, whereas for $y < -\min_i S_i$ some book has
$\mathrm{lo}_i(y) = T > R_s$, forcing $-\min_i S_i \le \ys \le U$. Minimality gives $\Phi(\ys) \le R_s < \Phi(\ys - 1)$,
so the box meets $\sum_i p_i = R_s$, greedy slack allocation telescopes by Lemma~\ref{lem:telescope}, and $M_K =
\max(R_s - \Phi(\ys - 1), 0) = 0$. Part~(c) is $\ind{E_i(m) - y > 0} = \ind{m < \mathrm{lo}_i(y)}$.
\end{proof}

\begin{thm}[coupled conversion clearing]\label{thm:coupled}
Under $\mathcal{F}_{\mathrm{prep}}$, ideal private channels, $n \ge 3f+1$, and $2\max(2U+1, KT) + 1 \le P$, the coupled
protocol of Section~\ref{sec:coupled} realizes $\mathcal{F}_{\mathrm{coupled}}$ with statistical distance $0$ against
any static malicious adversary corrupting at most $f$ validators and any traders.
\end{thm}
\begin{proof}
By Lemmas~\ref{lem:falling}(b) and~\ref{lem:tiling}, every compared integer satisfies $|E_i(m) - y| \le 2U + 1$,
$|\Phi(y) - R_s| \le KT$, and $|\mathit{slack} - W_i| \le KT$; every opened outer-search bit equals $\ind{y < \ys}$;
every opened price equals $p_i^\star$ (leaving counterfactual $\mathrm{lo}_i(y)$ unopened); and adding a $(2B_i+1)$-st
place to book $i$'s fill sequence computes $M_{2B_i} = \max(S_i + \ys - D_{i,\ge}(p_i^\star), 0)$ when free disposal
leaves minted units unsold at $p_i^\star = 0$. All other openings consume fresh masks from $\mathcal{F}_{\mathrm{prep}}$,
so Lemma~\ref{lem:masked} yields exact simulation.
\end{proof}

\begin{lem}[transmission-link staircase clamping]\label{lem:link}
For any integer-convex function $\varphi : \Z \to \Z$ with discrete slopes $\varphi'(t) = \varphi(t+1) - \varphi(t)$ and
any link capacity $c \ge 0$, $\psi(t) = \min_{s \in \Z}\{\varphi(s) + c|s - t|\}$ is convex on $\Z$ with slopes
$\psi'(t) = \min(\max(\varphi'(t), -c), c)$.
\end{lem}
\begin{proof}
Let $a = \min\{t : \varphi'(t) \ge -c\}$ and $b = \min\{t : \varphi'(t) > c\}$. For $a \le t \le b$, moving $s$ away
from $t$ saves at most $c$ per step in $\varphi$ while paying $c$ per step, so $s = t$ is optimal and
$\psi'(t) = \varphi'(t) \in [-c, c]$. For $t < a$ the unique minimizer is $s = a$, giving $\psi(t) = \varphi(a) + c(a-t)$
and slope $-c$; symmetrically $s = b$ for $t > b$ gives slope $+c$.
\end{proof}

\subsection{Implemented preprocessing, channel, adaptive corruption, and QROM}\label{app:built}

\begin{thm}[active preprocessing]\label{thm:prep}
At $n = 3f+1$ over an authenticated broadcast board against a static adversary corrupting $|C| \le f$ validators, the
material output by a successful preprocessing attempt, jointly with the adversary's view across $M$ attempts and $q$
random-oracle queries, lies within statistical/computational distance
\begin{multline*}
  \eps_{\mathrm{prep}} = M\Bigl(f P^{-\theta} + \frac{1 + 2\sum_i (c_i - 1)}{P^d - P}\Bigr) \\
  + \frac{(\ell_{\mathrm{c}} + 1)\,q}{P^\theta} + \frac{(q + 2nM)^2}{2^{256}} + \eps_{\mathrm{sig}} + \eps_{\mathrm{rel}}
\end{multline*}
of $\mathcal{F}_{\mathrm{prep}}$ regardless of how many honest validators were excluded for lateness, where $\theta$ is
the per-dealer audit count, $d$ is the check extension degree, $c_i$ are the $\ell_{\mathrm{c}}$ folding chunk widths,
$\eps_{\mathrm{sig}}$ bounds ML-DSA-65 forgery, and
$\eps_{\mathrm{rel}} = M|H|(|H|-1)(\Adv^{\mathrm{ind\text{-}cca}}_{\mathrm{KEM}} + q/2^{256})$ covers lost honest deals
re-sent under per-attempt ML-KEM-768 relay keys ($\eps_{\mathrm{rel}} = 0$ under timely offline delivery, where no
honest validator is blamed and $M \le f(f+1) + 1$ plus chance shortages of probability $\le 2^{-24}$ per attempt).
\end{thm}
\begin{proof}
Full proof in the companion archive manuscript (\texttt{PROOF.md} \S8); the folded product-check soundness term
$(1 + 2\sum_i(c_i-1))/(P^d - P)$ ($\approx 2^{-162}$ per attempt at $P = 8191, d = 13$, chunks $16,16,16,13$; audit term
$2^{-127.8}$ over $1{,}123$ attempts at $\theta = 11$) and zero-error degree-$2f$ reconstruction at $|H_a| \ge 2f+1$ are
machine-checked as \isa{product\_check\_sound} and \isa{word\_exact}.
\end{proof}

\begin{lem}[committed ML-KEM channel]\label{lem:channel}
Replacing $\mathcal{F}_{\mathrm{ch}}$ by the committed per-ticket ML-KEM-768 and SHAKE256 channel changes the joint
view-and-output distribution by at most
\[
  \eps_{\mathrm{ch}} = \!\!\sum_{(o,j)\in H_{\mathrm{tr}}\times H}\!\!\Bigl(\Adv^{\mathrm{ind\text{-}cca}}_{\mathrm{KEM}} + \Adv^{\mathrm{ggm}}_{o,j} + \frac{q}{2^{256}}\Bigr) + \eps_{\mathrm{sig}} + \frac{q^2}{2^{256}}.
\]
\end{lem}

\begin{cor}[implemented static protocol]\label{cor:built}
Under timely offline delivery in the classical random-oracle model, the implemented protocol realizes
$\mathcal{F}_{\mathrm{price}}$ within $\eps_{\mathrm{prep}} + \eps_{\mathrm{ch}}$ (and $\mathcal{F}_{\mathrm{price}}$
with abort, including $\eps_{\mathrm{rel}}$, without offline timing assumptions).
\end{cor}

\begin{thm}[adaptive corruption and QROM transfer]\label{thm:adaptive}
(a)~With programmable SHAKE256 and heap erasures of attempt seeds/relay keys after preprocessing, slot keys at batch
fixation, and stock shares at batch termination, the bound $\eps_{\mathrm{prep}} + \eps_{\mathrm{ch}}$ holds against an
adversary that is static during preprocessing and thereafter adaptively corrupts any traders and additional validators up
to $f$ total validators during the batch's lifetime.
(b)~Against $q$ quantum random-oracle queries of depth $d_{\mathrm{q}}$, Theorem~\ref{thm:privacy}'s online clearing
simulation holds unchanged (zero random oracles), while the committed ML-KEM-768 channel (which never decapsulates under
unreleased keys once contacts are fixed, or reduces via~\cite{ambainis2018o2h,grilo2020reprog}) incurs square-root
one-way-to-hiding loss $O(\sqrt{d_{\mathrm{q}}\cdot(\sum \Adv^{\mathrm{ind\text{-}cpa}}_{\mathrm{K\text{-}PKE}} + q/2^{256})})$~\cite{arlynx2026silent}.
\end{thm}

\subsection{Shielded settlement binding and conservation}\label{app:settle}

\begin{lem}[off-MPC share binding]\label{lem:bind}
Let $|C| \le f$. If slot $o$ receives $2f+1$ validator confirmations of $\pi_{\mathrm{bind}}$ on
$(\mathit{mid}, b, o, \eta_o, \Delta_o, \hat{\kappa}_o, \mathit{cm}_D, R_o)$, then except with the proof system's
knowledge error and TurboSHAKE256 collision probability: $\Phi_0, \Phi_1$ equal the honest validators' degree-$f$ answer
polynomials, $\mathit{cm}_D$ locks worst-case collateral $w(o(\Delta_o))$ in asset $A(\varsigma_o)$ under holder
$\eta_o$, $\kappa = \hat{\kappa}_o + \rho_o \bmod P$, and at most one live slot in batch $b$ attaches to $\mathit{cm}_D$.
\end{lem}
\begin{proof}
Among $2f+1$ confirmers at least $f+1$ are honest and verified leaf $\ell_j$ against their true shares of the
degree-$\le f$ answer polynomials, pinning $(\Phi_0, \Phi_1)$ uniquely; the remaining claims follow from $\mathsf{BIND}$
clauses~1--7 and the first-confirmed admission rule.
\end{proof}

\begin{thm}[shielded settlement privacy and $f$-threshold conservation]\label{thm:settle}
Under random-oracle commitments, zero-knowledge and knowledge-sound JoinSplit, $\mathsf{BIND}$, and $\mathsf{SETTLE}$
proofs, finalized pool roots, and $2f+1$-signed result lists $M_b$:
(a)~for $|C| \le f$, the settlement protocol realizes $\mathcal{F}_{\mathrm{settle}}$ within
$\eps_{\mathrm{prep}} + \eps_{\mathrm{ch}} + \eps_{\mathrm{pool}} + N_{\mathrm{zk}}\eps_{\mathrm{zk}} + q_H 2^{-192}$,
because $(\hat{\kappa}_o, z_o) = (\kappa - \rho_o, x_o + \rho_o)$ has determinant $1$ over $\F_P^2$ and is jointly
uniform; and
(b)~defining a deposit's exercisable value as its note face $(A, w)$ before resolution or when absent from $M_b$ and its
$\mathsf{SETTLE}$ payout when resolved and listed, every pool transaction preserves total vault backing per asset
($\sum_o \delta_o = \sum_o x_o - S = 0$) whenever $|C| \le f$, whereas for $|C| > f$ every honest deposit still exits
uniquely via $\mathsf{SETTLE}$ (within its limit order at certified $\ps$) or note-read $\mathsf{REFUND}$.
\end{thm}

\subsection{Unimodular order language, equilibrium certificate, and ledger model}\label{app:lean}

The three theorems of this subsection are machine-checked in the Lean~4 module \texttt{PanZk.Bushel.UnimodularClearing}
(Table~\ref{tab:lean}). The module uses integers, lists, and determinants defined by cofactor expansion along the first
row; it imports no library of linear algebra.

\begin{thm}[total unimodularity of interval baskets]\label{thm:tu}
Call an integer column a \emph{network column} if its entries lie in $\{-1, 0, 1\}$ and it has at most one $+1$ and at
most one $-1$.
(a)~For every $n$, an $n \times n$ integer matrix whose columns are all network columns has determinant $-1$, $0$ or
$1$.
(b)~Let $K, m \ge 0$, let $g_1 < \dots < g_m$ be goods, and let $b_1, \dots, b_m$ be baskets, each a single good, the
complete set, or an interval $[l, r]$; a basket that names a good outside $0,\dots,K-1$ has the zero indicator. Then
the matrix $(\ind{g_i \in b_j})_{i,j}$ has determinant $-1$, $0$ or $1$.
(c)~$\det\bigl(\begin{smallmatrix}1 & 1\\ -1 & 1\end{smallmatrix}\bigr) = 2$.
\end{thm}
\begin{proof}
(a)~By induction on $n$ with the three cases of Section~\ref{sec:unimodular}; the case of a column with one nonzero
entry needs the determinant's invariance, up to sign, under moving a row to the top, which is proved from multilinearity
and the vanishing of a determinant with two equal rows. (b)~Subtracting each row from the next preserves the
determinant and maps every column of consecutive ones on the chosen rows to a network column; then~(a) applies.
(c)~By evaluation.
\end{proof}

\begin{thm}[soundness of the equilibrium certificate]\label{thm:cert}
An order $o$ has a basket $b_o$ as in Theorem~\ref{thm:tu}, a side, and a list of tiers $(\lambda_t, c_t)$ of limit
price and quantity; $q_o = \sum_t c_t$, $u_o(z)$ is the value of filling the tiers in listed order with $z \le q_o$
units, and $f_o(\beta) = \sum_t c_t\max(0, \lambda_t - \beta)$. For prices $p$, the basket price is
$\beta_o = \sum_{k \in b_o} p_k$. The supply of good $k$ at set flow $y$ is $S_k(y) = E_k + \sum_{o\ \mathrm{sells},\,k \in b_o} q_o + y$
for external supply $E$. A certificate $(p, x, \hat{f}, y, d)$ is \emph{accepted} for a book, $E$, and an optional
facility $(R_s, U)$ if $K > 0$; $p_k \ge 0$ and $d_k > 0 \Rightarrow p_k = 0$ for every good; $y = 0$ without a
facility, and otherwise $R_s \ge 0$, $|y| \le U$, $y < U \Rightarrow \sum_k p_k \le R_s$, and
$y > -U \Rightarrow \sum_k p_k \ge R_s$; for every order, $b_o$ names only goods below $K$, $x_o \le q_o$,
$\hat{f}_o = f_o(\beta_o)$, and $u_o(x_o) - x_o\beta_o = \hat{f}_o$; and for every good, $S_k(y) \ge 0$ and
$\sum_{o:\,k \in b_o} x_o + d_k = S_k(y)$. Then:
(a)~$u_o(z) - z\beta \le f_o(\beta)$ for every tier list, every $\beta$, and every $z \le q_o$, with equality attained
by the greedy fill when limits are non-negative and non-increasing;
(b)~for an accepted certificate, $u_o(z) - z\beta_o \le u_o(x_o) - x_o\beta_o$ for every order and every $z \le q_o$;
$y'(\sum_k p_k - R_s) \le y(\sum_k p_k - R_s)$ for every $|y'| \le U$; $p_k d_k = 0$ for every good; and
$\sum_o u_o(x_o) = \sum_k p_k S_k(y) + \sum_o f_o(\beta_o)$;
(c)~for an accepted certificate and any fills $x'$ with $x'_o \le q_o$ and $\sum_{o:\,k \in b_o} x'_o \le S_k(y)$ for
every good, $\sum_o u_o(x'_o) \le \sum_o u_o(x_o)$;
(d)~if $(p, x, \hat{f}, y, d)$ and $(p', x', \hat{f}', y', d')$ are accepted for the same book, supply, and facility,
then so is $(p, x', \hat{f}'', y', d')$ with $\hat{f}''_o = f_o(\beta_o)$ at $p$; and if the first carries a list of
tight constraints, each leaving a prefix node already reached from node $0$, that reaches every node $0,\dots,K$, then
$\sum_{k<j} p_k \le \sum_{k<j} p'_k$ for every $j \le K$.
\end{thm}
\begin{proof}
(a)~is Fenchel--Young for a piecewise-linear function, by induction on the tiers. (b)~follows from~(a) and the
acceptance conditions; the welfare identity is the sum of the per-order equalities with
$\sum_o x_o\beta_o = \sum_k p_k(S_k(y) - d_k)$ and $p_k d_k = 0$. (c)~sums~(a) at $p$ over the orders and uses
$p_k \ge 0$. (d)~Weak duality at $p$, applied to the second
allocation, is an equality by the two welfare identities, so each of its terms is tight: every order of the second
allocation is a best response at $p$, its unsold goods have price zero at $p$, and its set flow is optimal at $p$,
which is the exchange. Each tight constraint of the witness is a difference constraint on prefix sums that $p'$ also
satisfies, by the exchange, and summing along the path from node $0$ gives the bound.
\end{proof}
Acceptance is decided in $O(M_{\mathrm{tier}} + K)$ integer operations, where $M_{\mathrm{tier}}$ is the total number of
tiers across the $M$ orders: prefix sums of $p$ and per-good interval sums take $O(M + K)$, and $u_o(x_o)$ and
$f_o(\beta_o)$ take one pass over the tiers of $o$. When tiers per order are bounded by a constant,
$M_{\mathrm{tier}} = O(M)$ and the cost is $O(M + K)$ (operation counts refer to
\texttt{verify\_walrasian\_certificate}).

\begin{thm}[ledger conservation, exits, and the $>f$ boundary]\label{thm:ledger}
A ledger state is a list of notes, a set of spent positions, a status per batch (open, posting, resolved with a price
and a list, or dead), and a vault per asset. A note is ordinary, with an asset, an amount, and an owner, or a deposit,
with its own asset and amount and its terms $(b, L, q, \varsigma, \mathit{holder}, \omega)$. The steps are: shield;
deposit, which splits an unspent ordinary note while batch $b$ is open; post a result before $T_{\mathrm{res}}$;
resolve before $T_{\mathrm{res}} + T_{\mathrm{post}}$; mark dead, at the deadline of the batch's current status or on a
certified stop, and never after resolution; settle, for an unspent deposit that is listed in its resolved batch and
holds exactly its worst-case collateral $w(L, q, \varsigma)$ in asset $A(\varsigma)$; and refund, for an unspent
deposit whose batch is dead, or resolved without listing it, or resolved while it lacks that collateral. The claim of a
deposit is its payout if it could settle and its own face otherwise.
(a)~If every resolve step lists distinct, unspent deposits of its batch that hold their worst-case collateral, with
fills $x_o \le q_o$, a buyer filled only at $\ps \le L_o$, and $\sum_o \delta_o = 0$, then in every state reachable
from the empty ledger and for every asset the claims of the unspent notes sum to the vault.
(b)~Every refund step appends exactly one ordinary note with the deposit's own asset and amount; and no settle step
exists for a deposit whose asset and amount differ from its worst-case collateral.
(c)~If no confirmed reservation naming a deposit is held by anyone but the holder in its terms, then the holder's
confirmed slot is among the admitted slots regardless of how many other reservations name the deposit before it.
(d)~At any time from $T_{\mathrm{res}} + T_{\mathrm{post}}$ on, every unspent deposit can settle, or refund, or refund
after one mark-dead step.
(e)~Replace the resolve step by one that accepts every price and every list, and let settle pay the fill
$x_o = q_o$ if $\ps < L_o$, $x_o = 0$ if $\ps > L_o$, and otherwise the listed value if it is at most $q_o$ and $0$ if
not. Then every step from every state either leaves a given unspent deposit in place, or refunds its own asset and
amount to $\omega$, or settles it with $x_o \le q_o$, $x_o > 0 \Rightarrow \ps \le L_o$,
$x_o < q_o \Rightarrow L_o \le \ps$, a fill that maximizes $(\pi(L_o) - \pi(\ps))\,x$ over $x \le q_o$, and payouts
equal to $(1 - \varsigma_o)\pi(L_o)q_o - \pi(\ps)\delta_o$ in money and $\varsigma_o u q_o + u\delta_o$ in goods without
truncation; (d) holds unchanged; (a) holds on the runs whose lists are fixed points of the fill rule and satisfy the
conditions of~(a); and there is a run with one buyer, no seller, and $\ps < L_o$ after which the claims in goods exceed
the vault.
\end{thm}
\begin{proof}
(a)~By induction on the run with the invariant that spent positions are in range, using the accounting of
Section~\ref{sec:solvency}: only resolve changes claims without moving tokens, by $-\pi(\ps)\sum_o\delta_o$ in money
and $u\sum_o\delta_o$ in goods. (b)--(e)~By case analysis on the step relation; for~(e), on runs with fixed-point and
netted lists every step of the altered ledger is a step of the original one.
\end{proof}
In the terms of the model, a deposit's holder and payout owner are public keys named by number, the hypothesis
of~(c) is the admission rule that $\mathsf{BIND}$ enforces, and a note is named by its position. The commitments,
nullifiers, and Merkle paths of the implemented ledger, and the hiding of amounts, are outside the model and are covered
by Lemma~\ref{lem:bind} and Theorem~\ref{thm:settle}.

\begin{table*}[t]
\caption{Machine-checked theorems of the Lean~4 module \texttt{PanZk.Bushel.UnimodularClearing}. Every theorem listed
is under the module's closing axiom check, which admits only the three axioms of Lean's standard library.}\label{tab:lean}
\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}>{\RR}p{2.6cm}>{\RR}p{7.4cm}>{\RR}X@{}}
\toprule
Statement & Machine-checked theorems & Mathematical content \\
\midrule
Theorem~\ref{thm:tu} & \lean{network\_incidence\_det\_tu}, \lean{interval\_complete\_set\_tu}, \lean{ann\_bo\_not\_tu}, \lean{witness\_interval\_complete\_set\_4x4} &
  Determinant $-1$, $0$ or $1$ for network columns of every size and for every square submatrix of interval, single-good, and complete-set baskets; determinant $2$ for Ann/Bo; a $4 \times 4$ instance \\
\addlinespace[2pt]
Theorem~\ref{thm:cert}(a)--(c) & \lean{fenchel\_young\_le}, \lean{fenchel\_young\_tight}, \lean{basketPrice\_eq\_prefix\_diff}, \lean{venue\_maximizes\_profit}, \lean{walrasian\_certificate\_sound}, \lean{walrasian\_welfare\_optimal}, \lean{witness\_walrasian\_k3\_equilibrium} &
  Fenchel--Young inequality and its tightness; basket price as a difference of prefix sums; venue optimality; certificate soundness and welfare optimality; an accepted $K = 3$ certificate with a facility \\
\addlinespace[2pt]
Theorem~\ref{thm:cert}(d) & \lean{equilibrium\_exchange}, \lean{tight\_demand\_interval}, \lean{least\_prefix\_witness\_sound}, \lean{witness\_mixed\_alt\_has\_no\_least\_prefix\_witness} &
  Exchange of prices between certificates; a tight fill lies in the demand interval; least prefix sums from a tight-arc witness; a second equilibrium of one book that admits no witness \\
\addlinespace[2pt]
Theorem~\ref{thm:ledger}(a)--(d) & \lean{payout\_accounting\_identity}, \lean{settle\_refund\_conserves\_value}, \lean{cs1\_no\_refund\_or\_settle\_minting}, \lean{cs2\_squatter\_cannot\_block\_honest\_holder}, \lean{cs3\_no\_dead\_batch\_lockup}, \lean{witness\_settle\_refund\_run} &
  Exact payouts; per-asset conservation on every run with valid netted lists; refunds of the deposit's own face and no settlement without collateral; admission of the holder's slot; an exit for every deposit after the deadline; a concrete run \\
\addlinespace[2pt]
Theorem~\ref{thm:ledger}(e) & \lean{corrupt\_committee\_individual\_trader\_safe}, \lean{corrupt\_committee\_exit\_always\_enabled}, \lean{mismatched\_deposit\_cannot\_settle\_but\_refunds}, \lean{netted\_corrupt\_run\_conserves\_value}, \lean{witness\_corrupt\_committee\_breaks\_conservation} &
  Limit-respecting settlement and exit liveness when resolution is unconstrained; conservation when lists net, and a run on which it fails when they do not \\
\bottomrule
\end{tabularx}
\end{table*}

\subsection{Machine-checked statements in Isabelle}\label{app:isabelle}

\begin{table*}[t]
\caption{Machine-checked theorems in the 19-theory Isabelle/CryptHOL session \isa{Function\_Release}. Theory names
starting with an underscore omit the prefix \isa{Function\_Release}.}\label{tab:isabelle}
\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}>{\RR}p{3.6cm}>{\RR}p{6.8cm}>{\RR}X@{}}
\toprule
Theory & Machine-checked theorems & Mathematical content \\
\midrule
\isa{Function\_Release} & \isa{equilibrium\_iff\_interval}, \isa{price\_least\_equilibrium}, \isa{price\_equilibrium}, \isa{fills\_demand}, \isa{sum\_fills} &
  Theorem~\ref{thm:price}(a): Walrasian equilibrium interval and leastness of $\ps$ \\
 & \isa{order\_at\_price}, \isa{price\_is\_highest\_bid}, \isa{price\_no\_buyer}, \isa{no\_trade\_when\_separated}, \isa{no\_trade\_example}, \isa{tie\_order\_example} &
  Theorem~\ref{thm:price}(c)--(e): exact-price leakage and trade/no-trade indistinguishability \\
\isa{\string_Clamp} & \isa{fills\_telescoped}, \isa{nothing\_left\_at\_equilibrium}, \isa{fills\_at\_price}, \isa{clip}, \isa{ex\_falling\_clip} &
  Lemmas~\ref{lem:telescope} and~\ref{lem:falling}(a): telescoped fill difference, zero post-batch residual, and $O(\sqrt{m})$ falling-sequence block clamp \\
 & \isa{side\_\allowbreak{}aware\_\allowbreak{}maximizes\_\allowbreak{}crossing\_\allowbreak{}trade}, \isa{side\_\allowbreak{}aware\_\allowbreak{}at\_\allowbreak{}clearing\_\allowbreak{}price}, \isa{side\_\allowbreak{}aware\_\allowbreak{}tie\_\allowbreak{}trades}, \isa{side\_\allowbreak{}fills\_\allowbreak{}demand}, \isa{sum\_\allowbreak{}side\_\allowbreak{}fills} &
  Theorem~\ref{thm:price}(b): side-aware crossing executes $\min(\Bge(\ps),\Ale(\ps))$ trades (maximal over all equilibria), conserves $S$, and trades in both tie orders \\
 & \isa{side\_\allowbreak{}fill\_\allowbreak{}telescoped}, \isa{resid\_dec}, \isa{resid\_bound}, \isa{resid\_end}, \isa{R\_place}, \isa{clst\_len}, \isa{ccmp\_mono}, \isa{cmul\_mono} &
  Equation~\eqref{eq:telescope} for the length-$2B$ residual sequence, its bound $\beta$, the bound on place sums, and the number of products and comparisons at width $\lceil\sqrt{m}\rceil$ \\
\isa{\string_Coded} & \isa{wsearch\_threshold}, \isa{coded\_search\_finds\_price}, \isa{coded\_search\_forms}, \isa{coded\_row}, \isa{coded\_at\_next}, \isa{coded\_strict\_next}, \isa{coded\_last} &
  Multi-digit $2^s$-way search returns $\ps$, never emits non-monotone signs, and maintains digit invariants \\
\isa{\string_View}, \isa{\string_Clearing}, \isa{\string_Openings}, \isa{\string_Instance} & \isa{linear\_view}, \isa{mvals\_uniform}, \isa{masked\_transcript\_view}, \isa{string\_uniform}, \isa{beaver\_view}, \isa{sign\_value}, \isa{cmp\_out}, \isa{clearing\_view}, \isa{opened\_simulated}, \isa{simout\_opens}, \isa{ex\_units}, \isa{ex\_blocks}, \isa{ex\_same\_view} &
  Lemmas~\ref{lem:string}--\ref{lem:masked}, and, for an earlier protocol without the clamp and validators that follow it, view invariance, executable opening list, and $\mathrm{GF}(3329)$ instances ($n = 4, f = 1$) \\
\midrule
\isa{\string_Robust}, \isa{\string_Order}, \isa{\string_Gadgets}, \isa{\string_Compare} & \isa{decoded\_right}, \isa{dec\_live}, \isa{dealt\_shift}, \isa{blk\_bij}, \isa{cadd\_bij}, \isa{csub\_uniform}, \isa{prods\_sim}, \isa{gts\_sim} &
  Unique degree-$f$ decoding against $f$ errors/delays, masked-order bijection, and active Beaver/comparison simulations \\
\isa{\string_Rounds}, \isa{\string_Stock}, \isa{\string_Tickets}, \isa{\string_Ends} & \isa{clamp\_sim}, \isa{fill\_sim}, \isa{clear\_sim}, \isa{vrun\_lrun}, \isa{stock\_suffices}, \isa{place\_rl}, \isa{owner\_reads\_fill}, \isa{sclr\_ends} &
  Round-by-round active simulation of search, clamp, and 13-limb certificate, stock sufficiency, shared table rotation, and all-or-nothing abort handling \\
\isa{\string_Malicious}, \isa{\string_Malicious\_Instance} & \isa{malicious\_private}, \isa{malicious\_correct}, \isa{malicious\_trades}, \isa{real\_lossless}, \isa{ex\_certificate}, \isa{ex\_clamp} &
  Theorems~\ref{thm:privacy} and~\ref{thm:correct}(a)--(e) for the clamped protocol in both modes, instantiated over $\mathrm{GF}(3329)$ at $n = 4, f = 1$ \\
\isa{\string_Check} & \isa{product\_check\_sound}, \isa{word\_exact} &
  Theorem~\ref{thm:prep}: adaptive-challenge folded product-check soundness and exact $2f+1$-honest degree-$2f$ products \\
\isa{\string_Certificate} & \isa{cert\_uniform}, \isa{cert\_prg}, \isa{cert\_rom}, \isa{limbs\_sum}, \isa{acc\_terms}, \isa{cert\_meaning}, \isa{ex\_cert\_rom} &
  Theorem~\ref{thm:correct}(f): soundness for uniform, pseudorandom, and random-oracle weights, limbs as coordinates, and what vanishing terms imply \\
\bottomrule
\end{tabularx}
\end{table*}

Table~\ref{tab:isabelle} catalogs every theory of \isa{Function\_Release}. Every locale carries a concrete machine-checked
interpretation (\isa{ex\_units}, \isa{ex\_blocks}, \isa{ex\_certificate}, \isa{ex\_clamp}, \isa{ex\_falling\_clip})
verifying non-vacuity of its hypotheses.

\section{Secondary material}\label{app:secondary}

\subsection{Digit decomposition and multi-way search}\label{app:search}

\begin{figure}[t]
\centering
% The 4-way search over 256 levels for the price 156 = (2,1,3,0) in base 4. Signs are 1[m < p*].
\begin{tikzpicture}[x=1cm,y=1cm]
\def\W{6.6}
% \step{y}{part holding the price}{lo}{a}{b}{c}{hi}{signs a b c}
\newcommand\step[9]{%
  \fill[black!18] (0.25*\W*#2,#1) rectangle (0.25*\W*#2+0.25*\W,#1-0.5);
  \draw (0,#1) rectangle (\W,#1-0.5);
  \foreach \i in {1,2,3} \draw (0.25*\W*\i,#1) -- (0.25*\W*\i,#1-0.5);
  \foreach \i/\t in {0/{#3},1/{#4},2/{#5},3/{#6}} \node[font=\scriptsize] at (0.25*\W*\i+0.125*\W,#1-0.25) {\t};
  \foreach \i/\b in {1/#7,2/#8,3/#9} \node[draw,circle,fill=white,inner sep=0.9pt,font=\scriptsize] at (0.25*\W*\i,#1) {\b};}
\newcommand\zoom[2]{\draw[densely dashed,black!60] (0.25*\W*#2,#1-0.5) -- (0,#1-1.35) (0.25*\W*#2+0.25*\W,#1-0.5) -- (\W,#1-1.35);}
\zoom{0}{2}\zoom{-1.35}{1}\zoom{-2.7}{3}
\step{0}{2}{0--63}{64--127}{128--191}{192--255}{1}{1}{0}
\step{-1.35}{1}{128--143}{144--159}{160--175}{176--191}{1}{0}{0}
\step{-2.7}{3}{144--147}{148--151}{152--155}{156--159}{1}{1}{1}
\step{-4.05}{0}{156}{157}{158}{159}{0}{0}{0}
\foreach \y/\d in {0/2,-1.35/1,-2.7/3,-4.05/0} \node[font=\scriptsize,anchor=west] at (\W+0.12,\y-0.25) {digit \d};
\node[font=\scriptsize] at (0.125*\W,-4.9) {$\ps=156$};
\draw[->] (0.125*\W,-4.55) -- (0.125*\W,-4.72);
\end{tikzpicture}
\caption{A 4-way search over $256$ levels in four 2-bit digits for $\ps = 156 = (2,1,3,0)_4$. Circles denote opened
signs $\ind{m < \ps}$; each step zooms into the shaded interval.}\label{fig:search}
\end{figure}

One undecomposed 256-level table costs $247$ offline products per slot; two 4-bit digits cost $37$, and four 2-bit
digits cost $13$, adding one online \texttt{reach} round and one masked opening per order for each extra digit (plus digit~$1$
for multi-unit blocks, whose quantity $q_o$ is secret). Splitting each digit $2^s$ ways opens $2^s - 1$ signs per step
(Figure~\ref{fig:search}), taking $24$, $12$, or $6$ search rounds across $256$ levels for $s \in \{1, 2, 4\}$.

\subsection{Complete traffic and order-size measurements}\label{app:costs}

\begin{table*}[t]
\caption{\emph{Measured} (\texttt{traffic.out}, \texttt{coupled.out}). Kilobytes sent per validator per batch among the
committee at $n = 100$, $f = 33$, $1{,}000$ orders, one fault-free run per row, for the construction of
Section~\ref{sec:clearing} (side-aware clamp on $2B$ residuals; 13 certificate limbs in the certified rows). Elements
pack at $13$ bits (unit and coupled) or $19$ bits (blocks up to $255$ units). Each standalone signed round statement is
$3{,}385$\,B ($76$\,B statement + $3{,}309$\,B ML-DSA-65 signature); ``in votes'' replaces each by a $32$\,B root.
Excludes trader ciphertexts ($1{,}312.0$\kB{} received) and private replies ($453.0$\kB{} for unit orders and coupled books,
$454.0$\kB{} for blocks).}\label{tab:allcosts}
\centering\footnotesize\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{@{}llrrrrrrrrrr@{}}
\toprule
 & & Digit & & & \multicolumn{2}{c}{Clearing (kB)} & \multicolumn{3}{c}{Preprocessing (kB)} & & Total, \\
Configuration & Search & bits & Rounds & Cmp / Mul & values & signed & values & signed & paths & Total & in votes \\
\midrule
1-good unit, uncertified & bisection & 8 & 32 & 97 / 7{,}129 & 25.0 & 111.7 & 1{,}913.3 & 84.6 & 34.5 & 2{,}169.1 & 1{,}974.6 \\
 & bisection & 4 & 33 & 97 / 7{,}129 & 26.6 & 115.1 & 565.6 & 81.2 & 34.5 & 823.1 & 628.6 \\
 & bisection & 2 & 35 & 97 / 7{,}127 & 29.8 & 121.9 & 415.4 & 74.5 & 34.5 & 676.1 & \textbf{481.6} \\
 & 4-way & 2 & 23 & 101 / 7{,}136 & 29.9 & 81.2 & 420.4 & 74.5 & 34.5 & \textbf{640.6} & 486.3 \\
 & 16-way & 4 & 15 & 119 / 7{,}168 & 26.8 & 54.2 & 594.3 & 81.2 & 34.5 & 791.0 & 656.9 \\
\midrule
1-good unit, certified & bisection & 4 & 35 & 97 / 8{,}125 & 29.9 & 121.9 & 577.1 & 81.2 & 34.5 & 844.6 & 643.4 \\
 & 4-way & 2 & 25 & 101 / 8{,}137 & 33.2 & 88.0 & 432.1 & 74.5 & 34.5 & \textbf{662.3} & \textbf{501.3} \\
 & 16-way & 4 & 17 & 119 / 8{,}171 & 30.1 & 60.9 & 605.5 & 81.2 & 34.5 & 812.4 & 671.5 \\
\midrule
1-good multi-unit ($q \le 255$) & bisection & 4 & 34 & 97 / 7{,}129 & 41.2 & 118.5 & 2{,}331.4 & 91.4 & 34.5 & 2{,}617.1 & 2{,}409.2 \\
 & bisection & 2 & 36 & 97 / 7{,}129 & 46.0 & 125.2 & 2{,}000.2 & 91.4 & 34.5 & \textbf{2{,}297.4} & \textbf{2{,}082.8} \\
 & 4-way & 2 & 24 & 101 / 7{,}137 & 46.0 & 84.6 & 2{,}058.8 & 91.4 & 34.5 & 2{,}315.4 & 2{,}141.0 \\
 & 16-way & 4 & 16 & 119 / 7{,}173 & 41.6 & 57.5 & 2{,}651.9 & 91.4 & 34.5 & 2{,}877.0 & 2{,}729.4 \\
\midrule
Coupled $K=3, T=64, R_s=50$ & bisection & 6 & 105 & 751 / 10{,}861 & 38.2 & 358.8 & 1{,}556.0 & 81.2 & 34.5 & 2{,}068.8 & 1{,}632.9 \\
 & 4-way & 6 & 65 & 981 / 12{,}283 & 43.2 & 223.4 & 1{,}991.2 & 81.2 & 34.5 & 2{,}373.6 & 2{,}071.8 \\
Coupled $K=8, T=256, R_s=200$ & bisection & 8 & 97 & 3{,}241 / 37{,}813 & 129.8 & 331.7 & 6{,}650.8 & 84.6 & 34.5 & \textbf{7{,}231.5} & \textbf{6{,}819.1} \\
 & 4-way & 8 & 65 & 4{,}735 / 53{,}062 & 181.8 & 223.4 & 9{,}086.6 & 91.4 & 34.5 & 9{,}617.8 & 9{,}305.9 \\
\bottomrule
\end{tabular}
\end{table*}

\begin{table}[t]
\caption{Per-order sizes at $n = 100$ with $1{,}000$ reservations sharing one block (\emph{measured} for clearing,
\emph{estimated} for the settlement proof and list encodings, whose circuits and wire format are not built).}\label{tab:size}
\footnotesize
\begin{tabularx}{\columnwidth}{@{}>{\RR}Xrr@{}}
\toprule
Artifact & Unit & Block \\
\midrule
Masked order with header (\emph{measured}) & 94\,B & 95\,B \\
With $\hat{\kappa}_o, R_o$ for $\mathsf{BIND}$ (\emph{derived}) & 128\,B & 130\,B \\
Signed cell on chain, containing it (\emph{measured}) & 780\,B & 781\,B \\
Reservation request + 51-sig receipt share (\emph{measured}) & 421\,B & 421\,B \\
\textbf{On chain in total} (\emph{measured}) & \textbf{1{,}201\,B} & \textbf{1{,}202\,B} \\
Trader sends / receives privately (\emph{measured}) & 131.2 / 45.3\kB & 131.2 / 45.4\kB \\
\midrule
Pool deposit JoinSplit (\emph{measured}, LiteSVM) & 268.9\kB & 268.9\kB \\
Off-chain $\mathsf{BIND}$ proof (\emph{estimated}, $2^{17}$ words) & 82--186\kB & 82--186\kB \\
Live-list entry in $M_b$ (\emph{estimated}) & 38\,B & 40\,B \\
\bottomrule
\end{tabularx}
\end{table}

Tables~\ref{tab:allcosts} and~\ref{tab:size} report every measured clearing setting and per-order wire footprint. An
earlier owner-dealt validity-proof variant required $278$\kB{} per order on chain ($448$\MB{} per $1{,}000$-order batch
with per-order receipts vs.\ $1.20$\MB{} here) and lost soundness whenever an honest validator's validity share arrived
late; pre-masked order slots eliminate both costs.

\subsection{The value of an abort option and deployment model}\label{app:abort}

\begin{table}[t]
\caption{\emph{Computed} by exact enumeration: option value of walking away for a party learning the clearing outcome
early, and smallest quarter-tick deposit deterring every abort, in ticks (``fixed'' vs.\ one ``rerun'' against the standing
counterparty).}\label{tab:abort}
\centering\footnotesize\setlength{\tabcolsep}{3.4pt}
\begin{tabular}{@{}llrrrr@{}}
\toprule
 & Learns & \multicolumn{2}{c}{Buyer priority} & \multicolumn{2}{c}{Seller priority} \\
Common shock & first & fixed & rerun & fixed & rerun \\
\midrule
none & buyer & 0 / 0 & 0 / 0 & 0 / 0 & 0 / 0 \\
 & seller & 0 / 0 & 0.222 / 2 & 0 / 0 & 0.139 / 2 \\
$1.00,\ \pm 2$ & buyer & 0.057 / 2 & 0.066 / 2 & 0.007 / 1 & 0.056 / 1 \\
 & seller & 0.002 / 1 & 0.306 / 4 & 0.002 / 1 & 0.208 / 4 \\
$2.00,\ \pm 8$ & buyer & 0.145 / 8 & 0.229 / 8 & 0.051 / 7 & 0.205 / 7 \\
 & seller & 0.031 / 7 & 0.524 / 10 & 0.027 / 7 & 0.392 / 10 \\
\bottomrule
\end{tabular}
\end{table}

Because our protocol fixes all admitted orders before the first opening and locks worst-case deposits in
Section~\ref{sec:joinsplit} so live slots cannot choose $\mathsf{REFUND}$, individual traders hold zero post-cutoff
abort optionality; Table~\ref{tab:abort} quantifies the option that would arise if orders were unfunded or if $>f$
validators aborted selectively after seeing $\ps$ (at $100\%$ annual Gaussian volatility, a 12\,s move exceeds $19$\,bp
with probability $10^{-3}$ and $37$\,bp at $10^{-9}$; over 60\,s, $43$\,bp and $83$\,bp). Posting $1{,}000$ orders with
reservations and receipt ($1.20$\MB{}, $10$ Ethereum blobs) priced at 22~December~2026 base fees costs roughly $\$0.02$
on Sui, $\$0.09$ on Solana, and $\$0.38$ on Ethereum (excluding settlement and ML-DSA-65 bridge verification, for which
lattice signature aggregation~\cite{zhang2026agg} compresses $32{,}768$ ML-DSA-44 signatures to $49.2$\,B each off chain).

\end{document}